\documentclass[12pt,letterpaper]{article}
\usepackage[margin=1.22in,headheight=17pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,booktabs,array,longtable,tabularx,xcolor,microtype,fancyhdr}
\usepackage[hyphens]{url}
\usepackage{hyperref}
\definecolor{ink}{HTML}{172C46}
\definecolor{link}{HTML}{145D75}
\hypersetup{pdfauthor={David Ganz},colorlinks=true,linkcolor=ink,citecolor=link,urlcolor=link,bookmarksnumbered=true}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{fact}[theorem]{Fact}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\allowdisplaybreaks[2]
\newcommand{\runningtitle}{Research manuscript}
\newcommand{\front}[2]{\hypersetup{pdftitle={#1}}\thispagestyle{plain}
\begin{center}\textcolor{link}{\rule{\linewidth}{1.1pt}}\par\vspace{1.1em}
{\LARGE\bfseries\color{ink}#1\par}\vspace{1.2em}
{\large David Ganz\par}\vspace{.5em}
{\small December 2026\par}
\end{center}
\begin{abstract}\noindent #2\end{abstract}
\par\vfill
\begin{quotation}\small
\noindent\textcolor{link}{\rule{\linewidth}{.5pt}}\par\medskip
\noindent\textbf{Keywords.} graph isomorphism, graph flips, graph minors, low-rank perturbations, graph canonization, list assignments.\par\medskip
\noindent\textbf{2020 Mathematics Subject Classification.}
Primary 05C60. Secondary 05C83, 05C85, 68Q27.
\end{quotation}\clearpage
\tableofcontents\clearpage}
\renewcommand{\runningtitle}{Equivariant recovery of hidden graph flips}
\begin{document}
\front{Equivariant Recovery of Hidden Graph Flips and Exact Recognition over Minor-Closed Classes}{Let a symmetric binary matrix with at most $p$ distinct rows alter the adjacency of a $d$-degenerate graph. We recover the alteration equivariantly up to $O((d+1)p)$ exceptional vertices in polynomial time given $d$, and encode the correction reversibly with $O(p)$ additional vertices. With neither parameter supplied a single transformation achieves $O((p+d+1)^2)$ error. Both orders are sharp for simultaneous matrix recovery. For a base class specified by finitely many excluded minors, we give an exact recognition and witness algorithm with computable fixed-parameter dependence on the binary rank bound and the forbidden family. Its main ingredient computes forbidden list-labeled minors for choosing neighborhoods of a bounded number of extra vertices. We also compute the maximum distance between admissible corrections. Canonization, isomorphism witnesses and exact isomorphism counts follow with an absolute polynomial exponent, with no computable bound asserted for the parameter factor in canonization.}
\newcommand{\Ftwo}{\mathbf F_2}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\iso}{\operatorname{Iso}}
\newcommand{\aut}{\operatorname{Aut}}
\newcommand{\hd}{\operatorname{dist}}
\newcommand{\tw}{\operatorname{tw}}
\newcommand{\dpred}{\mathsf{dp}}
\newcommand{\FOdp}{\mathsf{FO}{+}\mathsf{dp}}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\del}{\operatorname{del}}
\newcommand{\match}{\operatorname{match}}
\newcommand{\vcov}{\operatorname{vc}}
\newcommand{\corec}{\operatorname{cor}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\typ}{\operatorname{typ}}
\newcommand{\minorle}{\preccurlyeq}
\section{The recovery problem}

Partition a graph into a few parts and complement some of the rectangles of its adjacency matrix. A star forest can turn into a dense graph of large minimum degree. Even if the original graph is planar, the changed graph might contain arbitrarily large cliques. The alteration carries little information per vertex, but its description is hidden. We ask how accurately it can be removed, what this permits us to infer about the original graph, and when one can decide if the proposed explanation of the data is valid.

Two requirements on the answer lead to different mathematical problems. First, a procedure for comparing graphs should make its decisions in a way respected by every isomorphism. If several rows are equally useful as estimates of an unknown row, picking the first of them in input order can destroy this property. Second, the recovered sparse graph may differ from every valid sparse explanation. One must still decide whether the original input admits an explanation with the specified parameters. We address both requirements.

\subsection{Presentations and error}

All graphs are finite and simple unless extra structure is specified. The adjacency matrix $A$ of a graph on $V$ has zero diagonal. A binary presentation is an equality
\begin{equation}\label{eq:presentation}
 A=R+S\quad\text{over }\Ftwo,\qquad R=R^{\mathsf T}.
\end{equation}
The \emph{base} is the simple graph $F$ whose edges are the off-diagonal ones of $S$. Diagonal entries of the two summands coincide. They can be arbitrary, or one can require both diagonals to vanish. In all cases the recovery error below counts the diagonal.

A row type is an equality class of full rows of $R$. If there are at most $p$ types, symmetry gives a map $\tau:V\to[p]=\{1,\ldots,p\}$ and a symmetric binary table $B$ with
\[
 R(x,y)=B_{\tau(x),\tau(y)}.
\]
This includes a flip within a part when its diagonal table entry is one. The base graph changes on pairs of distinct vertices only. If $R$ has binary rank at most $k$, then $p=2^k$ suffices. A sequence of $k$ complementations within arbitrary subsets also fits the rank bound, by taking the sum of the outer squares of their incidence vectors and choosing the diagonal accordingly.

For matrices $P,R$ on $V$ define
\[
 \del(P,R)=
 \min\{|X|: X\subseteq V,\ P[V\setminus X,V\setminus X]
                       =R[V\setminus X,V\setminus X]\}.
\]
Thus a single exceptional vertex can account for an entire corrupted row and column. The minimum can be difficult to evaluate. We use it to state guarantees, without requiring the recovery algorithm to exhibit a minimizing set. It satisfies the triangle inequality by taking unions. A construction on matrices is \emph{equivariant} if a simultaneous permutation of input rows and columns results in the same permutation of output rows and columns. For an output with additional vertices we specify the extension of isomorphisms.

We will use the hereditary edge bound
\begin{equation}\label{eq:hereditary}
 |E(F[U])|\le d|U|\qquad (U\subseteq V).
\end{equation}
Every $d$-degenerate graph satisfies it by deletion in an order of small residual degrees. Conversely \eqref{eq:hereditary} implies degeneracy at most $2d$. The bound allows vertices of degree $|V|-1$, and places no sparsity condition on graphs obtained by contracting stars.

\subsection{Main results}

The first theorem gives separate statements for known and unknown density. In the first statement the number of types is entirely unknown. Costs count vertices, including those added to store the information needed to invert the recovery.

\begin{theorem}[Recovery with a density bound]\label{thm:main}
Given $A$ and a nonnegative integer $d$, a deterministic polynomial-time algorithm constructs an equivariant binary symmetric matrix $P$ and a vertex-colored graph $T_d(A)$ containing a distinguished copy of $V$. Put $b=2d+1$. For every presentation \eqref{eq:presentation} with at most $p$ types satisfying \eqref{eq:hereditary},
\[
 \del(P,R)\le 2200bp,\qquad |V(T_d(A))\setminus V|\le 9p.
\]
The graph induced on $V$ has adjacency $A+P$ off the diagonal. For all inputs with the same $d$, restriction to the distinguished vertices is a bijection
\[
 \iso(T_d(A),T_d(A'))\longrightarrow\iso(A,A').
\]
The construction accommodates pre-existing vertex colors. Neither the degree of the polynomial nor its leading constant depends on the promise parameters, with integers given in binary.
\end{theorem}

\begin{theorem}[Recovery without a density bound]\label{thm:universal}
There is a single deterministic polynomial-time transformation, with input $A$ alone, having the same restriction bijection. Simultaneously for all presentations as in Theorem~\ref{thm:main}, its matrix error is $O((p+d+1)^2)$ and it adds $O(p+d+1)$ vertices. More generally, for any fixed positive integers $u,v$, one can bound the error by
\[
 O_{u,v}\bigl(p^{1+v/u}+(2d+1)^{1+u/v}\bigr).
\]
For the matrix error, the linear product in Theorem~\ref{thm:main} and the quadratic worst-case bound here are sharp up to absolute constants. The exponents in the displayed trade-off also admit a joint lower bound.
\end{theorem}

These are statements about a single answer against all admissible presentations. Choosing a favorable presentation of each input would change the lower-bound problem. There is no uniqueness assumption on the unknown graph $F$.

The next result concerns exact membership. The graphs forbidden as minors are part of the parameter. For a finite nonempty family $\mathcal F$ of nonempty graphs, write $\operatorname{Ex}(\mathcal F)$ for the class avoiding every member as a minor. A template is simply a finite symmetric binary table, with optional restrictions on which of its labels a vertex may use.

\begin{theorem}[Effective recognition]\label{thm:exact}
There is a deterministic algorithm that decides whether $A$ has a presentation with $\rk R\le k$ and base in $\operatorname{Ex}(\mathcal F)$, and produces a presentation on acceptance. Its running time is
\[
 f(k,\mathcal F)(|V|+1)^{O(1)}
\]
for a \emph{computable} function $f$. One may prescribe zero diagonals. The same holds for a bound on the number of row types, or for a given finite family of allowed templates with vertex lists, parameterized by the templates and $\mathcal F$.
\end{theorem}

The proof includes an effective result on finite lists independent of matrix recovery. Fix a graph $J$ on a bounded set of extra vertices. Each vertex of a base graph has a list of allowed neighborhoods in $J$. We compute a finite set of obstructions to making the choices while excluding $\mathcal F$. An important feature is that the number of vertices with nonsingleton lists is unlimited. The obstruction argument provides a stopping test for the computation. A direct appeal to well-quasi-ordering would prove only existence of a finite list.

\begin{theorem}[Canonization and maps]\label{thm:canon}
On the rank-bounded and type-bounded classes of Theorem~\ref{thm:exact}, canonization, finding an isomorphism, computing the full isomorphism coset by a representative and generators when nonempty, and counting the isomorphisms exactly admit a uniform deterministic bound
\[
 g(k,\mathcal F)(|V|+1)^{O(1)}
\]
with the appropriate parameter in place of $k$ in the type-bounded case. All exponents are absolute. We do not obtain computability of $g$ from the excluded-minor canonization result used here.
\end{theorem}

We also give a polynomial-time rank reduction for an approximately correct matrix, an ambiguity bound linear in the rank for genuine sparse presentations, a criterion for exact recovery from rectangular repetition, and applications to finding a correction within linear rank-dependent error using a canonical form. These statements distinguish the price of equivariance, the price of an unknown parameter, and the extra requirement of producing a low-rank answer.

\subsection{Previous work and scope}

Gajarsk\'y and Kr\'al' \cite{GK} studied precisely the sparse recovery problem behind hidden flips. Their Algorithm~1 and Lemma~11 give a bound of $4000dK^6$ in the regime of that lemma, where $K$ counts pattern nodes. Their argument uses Hamming comparisons on successively smaller sets, remembers approximate rows, and charges mistakes to vertices still present late in the procedure. A deterministic choice among tied vertices need not be invariant under isomorphisms. Their motivation included first-order model checking. The work of Dreier, Gajarsk\'y and Pilipczuk \cite{DGP} on reversal of transductions gives a more general form of reconstruction for structurally bounded expansion. Its output specification permits a new sparse graph from which an interpretation recovers the input. Here the metric compares to a particular hidden summand in every presentation.

An especially close predecessor is Section~13 of the second version of the Hexagon manuscript contributed by Curticapean \cite{Curt2}. Theorem~13.1 there gives an equivariant, reversible polynomial transformation with deletion bound $O((1+p+d)^3)$. Section~10 of the first version \cite{Curt1} had a fourth-power bound. The second version also treats isomorphism under hidden flips of graphs of small treewidth and discusses excluded topological minors. We use its idea of encoding the witnesses by three sorts of incidence vertices and retaining all matches. The definition of what constitutes a match matters for our estimates. We match a row to an actual member of a stored set. We never need to bound the Hamming diameter of a connected component of the comparison graph. We prove agreement along a path separately on each sufficiently large target type.

The cited Hexagon manuscript reports additional isomorphism algorithms with strong quantitative guarantees. We make no claim to improve its general rank-width algorithms or its cited isomorphism-time bounds. None of those algorithms is needed to prove our recovery or recognition theorems. The bound on the \emph{number of deletions} in a reversible transformation measures a different resource from the time for isomorphism. For example, replacing a cubic by a quadratic parameter inside a quasipolynomial running-time expression may leave its asymptotic form unchanged.

The representation \eqref{eq:presentation} is global. A bound on the rank of a matrix that describes a single partition cut is a different condition. Even graphs with $R=0$ here can have large rank-width. Conversely, the requirement of a sparse base after one bounded-type alteration can be restrictive on dense graph classes. The results concern special families of graph isomorphism. A new recognition theorem for these families gives no polynomial running-time bound for unrestricted inputs with unbounded parameters.

\subsection{Outline of the arguments}

Three facts drive the recovery proof. A dense ball of similar observed rows supplies a vector determined by true types even when no one type is common in the ball. Such vectors agree on the large target classes throughout a connected set of balls. The order of removal then gives a fixed set of columns per target class on which wrong assignments are expensive. These facts bound the number of stored sets and the total of their erroneous output columns. A separate comparison across scales removes the need to know the density bound. It compares the possible answers directly, without access to a presentation.

For recognition we first reduce to graphs with a larger excluded clique minor. Once a bounded number of possible exceptional vertices are named, consistency between the low-rank labels on all remaining vertices becomes a finite condition on sets of labels. Only the neighborhoods of the exceptional vertices remain to be selected. We prove the list theorem by testing whether an incomplete collection of forbidden patterns is closed under making one more choice. A failure can be witnessed at computably bounded treewidth. This allows the use of monadic second-order satisfiability in the parameter-only computation. A different logic, first-order logic with disjoint paths, suffices on the unbounded-treewidth input.

\section{Rectangular errors and local evidence}\label{sec:rect}

We prove the estimation part for a finite alphabet $\Sigma$ with a fixed order. An entry is in error when its symbol differs from its hidden symbol. Only equality tests and a rule for resolving ties will be needed. In this section we do not assume symmetry. Let $A,R$ be arrays on $V\times V$. For subsets $I,J\subseteq V$ define
\[
 e(I,J)=|\{(x,y)\in I\times J:A(x,y)\ne R(x,y)\}|.
\]
Our hypothesis throughout the recovery analysis is
\begin{equation}\label{eq:rect}
 e(I,J)\le b(|I|+|J|)\qquad(I,J\subseteq V)
\end{equation}
for an integer $b\ge1$. For binary graph presentations, an edge of $F[I\cup J]$ contributes at most two ordered pairs, and there are at most $|I\cup J|$ diagonal discrepancies. Thus \eqref{eq:hereditary} gives \eqref{eq:rect} with $b=2d+1$. The estimate deliberately includes nonsquare rectangles. In the proof the rows of such a rectangle may have been removed long before the columns are processed.

Write $a_x^W$ and $r_x^W$ for the rows of $A$ and $R$ restricted to a set $W$ of columns. These rows can be read even when $x\notin W$. The distance between two rows on the same domain is the number of unequal coordinates. We use the word plurality for a most frequent symbol, taking the least symbol in a tie. For a binary alphabet with $0<1$, this gives zero on a tie.

Let $\mathcal C$ be the equality classes of the columns of $R$, and let $\mathcal U$ be the equality classes of its rows. Write $c=|\mathcal C|$ and $p_0=|\mathcal U|$. For a symmetric presentation these partitions coincide. When $y\in C\in\mathcal C$, use $R(x,C)$ to denote $R(x,y)$. These classes are only used in the proof.

\subsection{A ball need not contain a frequent type}

Consider a row $a_x^W$ with many other rows close to it. If almost all those rows have one type, the true row can be estimated by a familiar majority argument. We require a different conclusion when the rows come from as many different types as there are witnesses. A plurality of \emph{true} rows may then fail to be a true row at all. Its constancy on column classes is enough.

\begin{lemma}[Local estimate]\label{lem:local}
Suppose that $Z\subseteq V$, $|Z|\ge32b$, and
\[
 \hd(a_x^W,a_z^W)\le16b\quad(z\in Z).
\]
Let $\beta$ be the coordinatewise plurality of $r_z^W$ for $z\in Z$. Then $\beta$ is constant on each $C\cap W$ and
\[
 \hd(a_x^W,\beta)\le37b .
\]
\end{lemma}

\begin{proof}
The constancy follows by comparing the multisets at equal columns. Let $Y$ be the set of coordinates where $a_x^W$ disagrees with $\beta$. At each $y\in Y$, the symbol $A(x,y)$ occurs at most $|Z|/2$ times among the true entries $R(z,y)$. Otherwise a strict majority would force that symbol. Each difference $R(z,y)\ne A(x,y)$ entails an error at $(z,y)$ or a difference between the observed rows. Hence
\[
 \frac{|Z||Y|}{2}
 \le 16b|Z|+e(Z,Y)
 \le 17b|Z|+b|Y|.
\]
Rearrangement yields $|Y|\le 17b/(1/2-1/32)<37b$. The proof adds the costs over all target classes before invoking \eqref{eq:rect}.
\end{proof}

In particular the estimate gives a total of $37b$, even if many classes are smaller than $37b$. Bounding the number of exceptions separately within each class would introduce an additional factor $c$ here.

\begin{lemma}[Large column classes]\label{lem:localagreement}
Let $u,v$ each satisfy the hypotheses of Lemma~\ref{lem:local} on $W$, possibly with different witness sets. Suppose
\[
 \hd(a_u^W,a_v^W)\le256b.
\]
On every $C\cap W$ of size at least $2048b$ the two plurality vectors agree. This also holds if one of the two estimates was made on an earlier, larger domain and then restricted to $W$.
\end{lemma}

\begin{proof}
A disagreement on the class forces distance at least $2048b$ between the plurality vectors, by constancy. Their distance is at most $(37+256+37)b$ by the triangle inequality. Restriction to a smaller domain can only shorten the distances in Lemma~\ref{lem:local}.
\end{proof}

A key point is that this lemma compares discrete values on a class. Suppose one can get from $u$ to $v$ through many intermediate vertices by steps of length $256b$. Summing these lengths would give an estimate depending on the path. Equality of the values on a specified large class propagates unchanged along the path.

\subsection{Persistent target columns}

In a decreasing sequence of domains the same erroneous decision may occur many times. The next observation permits a single charge for the whole sequence.

\begin{lemma}[Charging a class]\label{lem:charge}
Let $W_1\supseteq W_2\supseteq\cdots\supseteq W_s$ be subsets of $V$. At some stages distinct rows $x$ are assigned symbols $\alpha_x$ for one fixed column class $C$. Each assigned row has a stage $i(x)$ satisfying
\[
 |W_{i(x)}\cap C|\ge 2048b,\qquad
 |\{y\in W_{i(x)}\cap C:A(x,y)\ne\alpha_x\}|\le293b .
\]
At most $2b$ of the assigned rows have $\alpha_x\ne R(x,C)$.
\end{lemma}

\begin{proof}
If there is any assignment, choose $2048b$ columns $J$ in the last domain intersection used. They occur in every earlier domain in the assertion. Each erroneous row has at least $(2048-293)b$ errors on $J$. If $I$ is the set of these rows, then
\[
 1755b|I|\le e(I,J)\le b(|I|+2048b).
\]
This implies $|I|\le 2048b/1754<2b$.
\end{proof}

The columns of $J$ can be chosen after all domains are known. They are never determined by the algorithm. If a class later becomes small, all of its remaining columns can be charged to one suffix of cardinality at most $2048b$. The large-class charge concerns mistaken row assignments. The small-class charge concerns the target coordinates themselves. Keeping these two accounts separate will be useful when counting how many sets the algorithm has to remember.

\section{An equivariant algorithm with a fixed density parameter}\label{sec:algorithm}

We now take $A$ symmetric, as in \eqref{eq:presentation}, but continue to allow a finite alphabet. All comparisons in this section are comparisons between observed rows. The parameter is $b$, and we use the following constants.
\[
 \begin{array}{c|r}
 \text{minimum ball size }M &32b\\
 \text{ball radius }\rho &8b\\
 \text{comparison radius }q &256b\\
 \text{large class threshold }\ell&2048b
 \end{array}
\]
The last constant enters only the proof. The algorithm maintains a decreasing set $W$ of active vertices, initially $V$. A record $i$ consists of a nonempty subset $X_i$ of rows, the domain $W(i)$ at its creation, its creation step, and the vector
\[
 P_i(y)=\operatorname{plurality}_{x\in X_i} A(x,y)\qquad(y\in W(i)).
\]
The sets $X_i$ will be pairwise disjoint. An index $i$ names an object, with no ordering assumed among records created at the same step.

\subsection{Removal and insertion rules}

Each step first tests for a match to an existing record. For $x\in W$ set
\[
 J_W(x)=\{i:\text{there is a }z\in X_i
                \text{ with }\hd(a_x^W,a_z^W)\le q\}.
\]
If any of these sets is nonempty, remove \emph{all} vertices with a nonempty set at once. For each such vertex put $J(x)=J_W(x)$ and let $\sigma(x)$ be the current step. Return to the start of a new step. The test uses all stored members on the smaller domain, including members removed many steps ago.

If there is no match, consider the closed balls
\[
 N_W(x)=\{z\in W:\hd(a_x^W,a_z^W)\le\rho\}.
\]
Call $x$ a center if $|N_W(x)|\ge M$. When there are no centers, terminate, assigning $\sigma(x)=\infty$ and $J(x)=\varnothing$ to the remaining vertices. Write $W_\infty$ for that remainder.

Otherwise set
\[
 U=\bigcup_{x\text{ a center}}N_W(x).
\]
On $U$ form the graph joining distinct $y,z$ at distance at most $q$ on $W$. For every connected component $X_i$ simultaneously create a record with $W(i)=W$ and the plurality vector above. Remove $U$ at this step. For $x\in X_i$ put $J(x)=\{i\}$ and assign the step to $\sigma(x)$. Repeat with the smaller domain. We call the vertices of $U$ \emph{stored} and those removed on a match \emph{matched}. A matched vertex never becomes a new witness for further matches.

Every component contains a whole ball of a center, since a ball has diameter at most $2\rho\le q$ and every member of $U$ lies in one. In particular $|X_i|\ge32b$. For each stored $x$, at least $32b$ members of its own component are at distance at most $16b$ from it at creation. These statements hold without any hidden presentation. Each nonterminal step removes a nonempty set, so there are at most $|V|$ such steps.

\subsection{Reading a symmetric correction}

For $x,y\in V$ whose removal times are both infinite, let $P(x,y)$ be the least symbol. Otherwise use the earlier endpoint. When $\sigma(x)<\sigma(y)$ take the least of the symbols
\[
 \{P_i(y):i\in J(x)\}.
\]
Use the reversed prescription when $y$ is earlier. In a finite tie take the least over both endpoint prescriptions, including when $x=y$. In a binary graph this is conjunction. Every vector consulted was created no later than the removal of the endpoint from which it is consulted. The coordinate being read therefore belongs to its domain. The rule yields a symmetric matrix without making choices inside a tie.

This construction is intrinsic to the input and $b$. In particular a permutation of the input need not preserve any names given to records during implementation. The records are carried to one another by their sets of vertices. The comparison graph, unions of balls, stored plurality vectors and removal times are all transported by a relabeling, step by step. Thus $P$ is equivariant. With a direct implementation there are $O(n^2)$ row comparisons per step on at most $n=|V|$ columns. The other steps, including storing all incidences and reading every entry, fit a polynomial bound with an absolute exponent. Large integer thresholds can be compared to row lengths or set sizes in binary.

\subsection{Why members are retained}

The distinction between a vector stored for reading the correction and a row stored for deciding a match is useful even in small examples. Consider an observed sequence of rows consisting of initial segments of a linearly ordered coordinate set. Successive rows can differ on a single coordinate, while the two extremes differ on the entire set. Repeating each row sufficiently often makes every row a center. A distance threshold can then place the entire sequence in one connected component. The component plurality is far from at least one extreme. In our proof two rows from distant parts of such a component can still be compared on a given large class of equal true columns. The estimate is local along each edge of the component. Replacing the match test with a comparison to the single vector $P_i$ would require a separate argument that sufficiently many later vertices recognize this vector.

The stopping test also has an important consequence. At any step on $W$, at most half the vertices can have more than $4b$ errors into $W$, since $e(W,W)\le2b|W|$. If $|W|\ge64bp_0$, some true row type has at least $32b$ vertices with at most $4b$ such errors. Their observed rows lie pairwise within $8b$. This gives a center whenever insertion is considered. We have proved
\begin{equation}\label{eq:remainder}
 |W_\infty|\le64bp_0.
\end{equation}
The empty graph satisfies this directly.

\section{Counting the records and the erroneous vertices}\label{sec:proof}

Fix a presentation for the analysis. The algorithm is already defined and will not be changed for this choice. For a stored vertex $x\in X_i$ apply Lemma~\ref{lem:local} on $W(i)$ using the set of all members of $X_i$ at distance at most $16b$ from $x$. Denote the resulting true plurality by $\beta_x$. It is defined only for the proof. For a column class $C$ with $|C\cap W(i)|\ge\ell$, the value of $\beta_x$ on $C\cap W(i)$ is independent of $x\in X_i$ by Lemma~\ref{lem:localagreement} along the edges of the component. Write this value as $\gamma_i(C)$.

\subsection{Coherence through later matches}

Let $W_x$ denote the domain immediately before removal of a vertex of finite removal time. For a stored $x$ this is its creation domain. A column class is \emph{large at $x$} if $|W_x\cap C|\ge\ell$. In this case $\gamma_i(C)$ is defined for every $i\in J(x)$. For a stored $x$ the observed row has at most $37b$ differences from this symbol on $W_x\cap C$. For a matched $x$, choose a witness $z\in X_i$ for the match. The row of $z$ has at most $37b$ such differences, and the observed distance to $x$ on $W_x$ is at most $256b$. Consequently
\begin{equation}\label{eq:match-coherence}
 |\{y\in C\cap W_x:A(x,y)\ne\gamma_i(C)\}|\le293b
 \qquad(i\in J(x)).
\end{equation}
Two different symbols cannot both satisfy this estimate on a set of size at least $2048b$. It follows that all matching records have the same symbol on this class. Call it $\gamma_x(C)$. This reasoning uses one edge of distance $q$ for a later match. Since matched vertices are never stored, an arbitrarily long chain of matches does not enter \eqref{eq:match-coherence}.

For each class $C$, Lemma~\ref{lem:charge} now shows that at most $2b$ vertices $x$ with $C$ large at $x$ have $\gamma_x(C)\ne R(x,C)$. Put all such vertices, for all classes, into $B_1$. We have
\begin{equation}\label{eq:bad1}
 |B_1|\le 2bc.
\end{equation}
The bound applies to stored and matched vertices together, including all members of every record. In particular, at a single large class $C$ in the creation domain of a record, at most $2b$ members of that record have the wrong true symbol for $C$. The exceptional members may depend on $C$.

\subsection{Controlling small target classes}

Choose for each $C$ the last $\min(\ell,|C|)$ vertices of $C$ in removal order, resolving ties arbitrarily for analysis. Let $Z$ be their union. Its size is at most $2048bc$. If $|W_x\cap C|<\ell$, every vertex of that intersection lies in $Z$. Indeed the whole removal step of $x$ is still present in $W_x$, so all ties in this suffix are included.

Some stored vertices may have many errors on these small classes. Define
\[
 B_2=\{x\in V:e(\{x\},Z)>64b\}.
\]
By \eqref{eq:rect}, if this set is nonempty we have
\[
 64b|B_2|< e(B_2,Z)\le b(|B_2|+|Z|).
\]
In particular $|B_2|\le 33bc$. For every stored $x$ outside $B_1\cup B_2$,
\begin{equation}\label{eq:typical}
 \hd(a_x^{W_x},r_x^{W_x})\le101b.
\end{equation}
On columns outside $Z$ the class is large at $x$ and $\beta_x$ gives its true bit, so Lemma~\ref{lem:local} bounds the total contribution there by $37b$. The remaining contribution is at most $64b$ by definition of $B_2$.

The set $B_2$ is used to bound the number of records. There will be no need to discard all of $B_2$ when evaluating $P$. This separation allows an entire component of stored vertices to have no member satisfying \eqref{eq:typical}.

\begin{lemma}[Record count]\label{lem:countrecords}
The number $m$ of records satisfies
\[
 m\le p_0+\frac{35}{32}c .
\]
For symmetric $R$ with at most $p$ types this gives $m\le3p$.
\end{lemma}

\begin{proof}
Call a stored vertex ordinary if it lies outside $B_1\cup B_2$. Two ordinary stored vertices of the same true row type created at the same step have observed distance at most $202b$ on their common domain. They lie in the same component. If created at different steps, restrict the earlier row to the later domain. The same distance bound holds there. The later vertex would have matched the earlier record, which rules out an insertion at that step. Thus each true row type contributes ordinary vertices to at most one record. At most $p_0$ records contain any ordinary vertex.

All other records are disjoint subsets of $B_1\cup B_2$ of size at least $32b$ each. Since $|B_1\cup B_2|\le35bc$, this gives the claim.
\end{proof}

\subsection{From columns of a record to entries of the correction}

We still have to relate the observed plurality $P_i$ to the symbols $\gamma_i(C)$. The vector $P_i$ may be far from every individual observed row in the component. For this final step the important fact is that only a few members have the wrong true bit on each large column class.

\begin{lemma}[Output errors of a record]\label{lem:recorderror}
For a record $i$, let $Y_i$ consist of the columns $y\in W(i)$ for which the class $C$ of $y$ satisfies $|W(i)\cap C|\ge\ell$ and $P_i(y)\ne\gamma_i(C)$. Then $|Y_i|\le3b$.
\end{lemma}

\begin{proof}
Put $s=|X_i|$. At a column of $Y_i$, at least $s/2$ observed entries in the record differ from $\gamma_i(C)$. By \eqref{eq:bad1} and its per-class proof, at most $2b$ true entries there differ from this symbol. Thus
\[
 (s/2-2b)|Y_i|\le e(X_i,Y_i)\le b(s+|Y_i|).
\]
Since $s\ge32b$ we get $|Y_i|\le bs/(s/2-3b)\le3b$.
\end{proof}

\begin{proposition}[Matrix estimate]\label{prop:matrix}
For a symmetric presentation satisfying \eqref{eq:rect} with at most $p$ true row types, the correction constructed in Section~\ref{sec:algorithm} satisfies $\del(P,R)\le2200bp$.
\end{proposition}

\begin{proof}
Discard
\[
 X=W_\infty\cup B_1\cup Z\cup\bigcup_i Y_i .
\]
Equations \eqref{eq:remainder} and \eqref{eq:bad1}, the bound on $Z$, and Lemmas~\ref{lem:countrecords} and \ref{lem:recorderror} give
\[
 |X|\le (64+2+2048+9)bp\le2200bp.
\]
Suppose $x,y\notin X$ and $\sigma(x)\le\sigma(y)$. The class $C$ of $y$ must be large at $x$ since $y\in W_x\setminus Z$. It was also large at the creation of every record $i\in J(x)$. Then
\[
 P_i(y)=\gamma_i(C)=\gamma_x(C)=R(x,y).
\]
The first equality uses $y\notin Y_i$, the second is match coherence, and the third uses $x\notin B_1$. In a tie the reversed argument gives the same symbol by symmetry. This includes $x=y$. Every symbol used in defining $P(x,y)$ therefore agrees with $R(x,y)$.
\end{proof}

\subsection{A variant for rectangular data}

Let $A_0$ be an array on $U\times V$ with disjoint row and column domains. Suppose $R_0$ has $p_1$ row types and $p_2$ column types. Suppose their error counts satisfy \eqref{eq:rect} on rectangles in $U\times V$. Form a symmetric array on $U\sqcup V$ using $A_0$ and its transpose in the two off-diagonal rectangles and a common fixed symbol on both square blocks. Do the same for $R_0$. For $I,J\subseteq U\sqcup V$, the two off-diagonal error estimates sum to at most
\[
 b\bigl(|I\cap U|+|J\cap V|+|I\cap V|+|J\cap U|\bigr).
\]
There are at most $p_1+p_2$ types. Proposition~\ref{prop:matrix} produces an estimate of $R_0$ with a total of at most $2200b(p_1+p_2)$ exceptional rows and columns. The procedure respects independent permutations of the two domains. It also handles several arrays at once by using the tuple of their entries as a symbol, provided the union of their disagreement positions satisfies the rectangular bound. No factor for the number of possible symbols enters the vertex estimate.

\section{Keeping every isomorphism}\label{sec:encoding}

The sparse graph obtained by adding $P$ to $A$ need not remember which entries were changed. The vectors in the records contain this information, but they live on different domains. We describe explicitly how to store them in a graph using a constant number of new vertices per record. We use the three-incidence construction of \cite[Section~13.2]{Curt2}, with the sets and matches produced here.

\subsection{The graph of the records}

Take a distinguished vertex of the output for each input vertex, using one common sort for the distinguished vertices. Retain the original colors as an additional color coordinate and add the removal step $\sigma(x)$ as another coordinate. Give the distinguished vertices the edges of $A+P$ off the diagonal. For each record $i$ add three vertices $a_i,b_i,c_i$ of three different new sorts, each also colored by the creation step. Insert the two edges $a_i b_i,b_i c_i$. These are the only edges with both ends new. The neighborhoods in the distinguished sort are as follows.
\[
\begin{array}{c|l}
\text{vertex} & \text{neighbors in }V\\ \hline
a_i & X_i\\
b_i & \{x:i\in J(x)\}\\
c_i & \{y\in W(i):P_i(y)=1\}
\end{array}
\]
The name $b_i$ here denotes a vertex of the middle sort and is unrelated to the rectangular error parameter. The creation step specifies the domain as the set of vertices with removal step at least the creation step. This convention includes a removal at the very same step.

\begin{lemma}[Invertibility]\label{lem:invert}
For every input, the graph just described determines the original graph on the distinguished vertices. An isomorphism of encoded graphs restricts to an isomorphism of the inputs. Every input isomorphism has a unique extension to the encoded graphs when the same trial parameter is used.
\end{lemma}

\begin{proof}
A path through the three new sorts specifies one record. The middle incidence sets give all the $J(x)$, and the third incidence sets together with the creation steps give all the vectors on their domains. The removal times tell which endpoint contributes to each bit of $P$. This reconstructs the off-diagonal correction and hence the original graph. Every operation is preserved by a color-preserving isomorphism.

Conversely, equivariance of the removal procedure carries the sets $X_i$ of each step to the sets of that step in the other input. Their incidence, the remaining two incidence families and the output on the distinguished vertices are all preserved. Mapping the three vertices of each record to those of the corresponding record gives an extension. The $X_i$ are nonempty and disjoint, so the image of each $a_i$ is forced by the original map. Its two partners in the path are then forced by their sorts.
\end{proof}

Proposition~\ref{prop:matrix}, Lemma~\ref{lem:countrecords} and Lemma~\ref{lem:invert} prove Theorem~\ref{thm:main}. In particular, deleting the new vertices and the exceptional set from the distinguished vertices leaves an induced subgraph of the actual base $F$. The deletion need only be known to exist to use a structural bound on the output.

\subsection{How a structural parameter changes}

Here are three consequences that require no assumption about an algorithm on the base class. Suppose $T$ is a graph with distinguished vertices and a set $X$ of at most $s$ vertices, including the additional vertices, such that $T-X$ is an induced subgraph of $F$. In our applications the auxiliary colors are ignored in the structural assertions.

\begin{proposition}\label{prop:structural}
Under these assumptions the following implications hold.
\begin{enumerate}[label=(\roman*)]
\item If $\tw(F)\le w$, then $\tw(T)\le w+s$ for $w\ge0$.
\item If $F$ excludes $K_h$ as a minor, then $T$ excludes $K_{h+s}$ as a minor.
\item If $F$ contains no subdivision of $K_h$, then $T$ contains no subdivision of $K_{h+s}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Restrict a tree decomposition of $F$ to the vertices of $T-X$ and add $X$ to every bag. If the decomposition would have no bags, use the single bag $X$. This proves (i). In a minor model at most $s$ disjoint branch sets meet $X$. Dropping those sets proves (ii).

A subdivision is described by branch vertices and paths between them having disjoint interiors and containing no branch vertices internally. Delete every branch vertex in $X$ from the index set of branches. For each vertex of $X$ internal to a path whose endpoints remain, delete one endpoint from that index set. Each vertex of $X$ costs at most one branch. All paths between surviving branches now avoid $X$. This proves (iii).
\end{proof}

For example, part (ii) uses $s\le2200bp+9p$ with given density. The conclusion applies even when no canonical deletion set of that size exists. Dropping a bounded number of vertices is a statement about a structural parameter, whereas picking vertices to drop is a choice problem. The graph construction avoids making the latter choice.

If a colored canonizer is available for the output class, transport the distinguished part of its form back using Lemma~\ref{lem:invert}. Give the distinguished vertices consecutive names in the order in which they occur in the canonical form. The resulting graph is a canonization of the original. Likewise an isomorphism representative restricts to a representative, and generators of the automorphism group restrict to generators on the original vertices. Since the restriction is bijective, the group orders agree. This argument applies unchanged to algorithms whose hypotheses are verified by (i) or (iii). It specifies a reduction even when the best available algorithms for those tasks have different running times.

\subsection{Examples of hidden structure}

Let $F$ be the disjoint union of any number of stars. Place the centers in one class and the leaves in another. Complementing between the classes produces a complete bipartite graph with one missing edge incident to each leaf. If the star sizes vary greatly, comparing the observed center rows by a fixed small Hamming threshold can separate every pair of centers. The leaves have rows that agree outside at most two coordinates. Once the leaves are removed, the comparisons among centers take place on a different domain. A record containing many leaves can have substantial error at the column of one very large center. The bound on $Y_i$ explicitly permits this.

For a second example, take any graph $L$ and replace each edge with many internally disjoint paths of length two. The resulting graph is $2$-degenerate, since every nonempty subgraph with an internal vertex has a vertex of degree at most two, and the remaining vertices form an independent set. Choose $L$ to be a clique. Every pair of old vertices then has arbitrarily many common neighbors, while contracting suitable disjoint stars gives back the clique. Thus a procedure that needs sparsity of the graph joining pairs with many common neighbors would need an additional hypothesis. Inequality \eqref{eq:rect} holds uniformly through this example. It supports recovery, though it need not support efficient isomorphism of the base.

Indeed even a single subdivision of every edge of a graph with its old vertices colored separately encodes graph isomorphism on arbitrary graphs. An isomorphism must carry old vertices to old vertices and edges to the new vertices with their endpoint pairs. Conversely each original isomorphism extends. In the uncolored setting attach three private leaves to each old vertex in addition to subdividing the edges. Old vertices now have degree at least three, new subdivision vertices have degree two and leaves have degree one. This preserves $2$-degeneracy and the same equivalence of isomorphism decisions. Thus the recovery theorem for all bounded degeneracy does not by itself reduce unrestricted isomorphism to a known polynomial case.

\section{Adapting to unknown parameters}\label{sec:unknown}

An algorithm using a supplied density bound can work without a supplied number of types. Going in the opposite direction requires care. A trial with a small value of $b$ may produce few records for reasons having nothing to do with the accuracy of its answer. A later trial may use a very different partition. To compare two trials it is enough to estimate the distance between the proposed corrections. We give a polynomial test that is invariant under permutations even when the disagreement graph has many maximum matchings.

\subsection{A comparison allowing diagonal errors}

For two symmetric matrices $P,Q$ on $V$, let $L$ be the vertices at which their diagonal entries differ. On $V\setminus L$ form the simple disagreement graph $D$ with an edge $xy$ if $P(x,y)\ne Q(x,y)$. Use the following linear program on $D$.
\[
 \lambda(D)=\min\left\{\sum_{x\in V(D)}z_x:
 \begin{array}{ll}
 z_x+z_y\ge1 & (xy\in E(D)),\\
 0\le z_x\le1 & (x\in V(D))
 \end{array}\right\}.
\]
Put $\eta(P,Q)=|L|+\lambda(D)$. The optimum value, which can be computed by rational linear programming \cite{Khachiyan}, is invariant. The set $L$ is compulsory. Outside $L$ the task is a vertex cover. Any cover gives a feasible zero-one vector and rounding up the coordinates at least $1/2$ covers every edge. Hence
\begin{equation}\label{eq:compare}
 \eta(P,Q)\le\del(P,Q)\le2\eta(P,Q).
\end{equation}
One can avoid a general linear program by taking a bipartite double cover of $D$. A vertex cover on the double cover gives a half-integral cover of $D$ by averaging its two copies. Conversely a fractional cover of $D$ lifts with twice its objective to the double cover. Integrality for bipartite vertex cover yields the same value. Either implementation uses only the value, so a particular optimizer has no effect on the comparison.

\subsection{Choosing a scale}

Fix positive integers $u,v$. Use scales $s=1,2,4,\ldots$ up to and including the first power of two at least $\max(1,|V|)$. At scale $s$ use the algorithm with rectangular parameter $s^v$ and let $m_s,P_s$ be the record count and the proposed matrix. The type budget for this scale is $s^u$. Define
\[
 D_s=2200s^{u+v}.
\]
Call a scale admissible if
\begin{equation}\label{eq:admissible}
 m_s\le 3s^u,\qquad
 \eta(P_s,P_t)\le D_s+D_t\quad\text{for every scale }t>s .
\end{equation}
Use the least admissible scale and its entire recording graph. The final scale is admissible because there are at most $|V|$ records and no comparisons at larger scales. All tests are invariant under relabeling. Thus the chosen trial gives the extension and restriction bijection of Lemma~\ref{lem:invert} on arbitrary pairs of inputs. One can include the selected scale in the distinguished colors. For the empty input use the empty graph.

\begin{proposition}[Scale comparison]\label{prop:scale}
Suppose $R$ has at most $p$ row types and satisfies \eqref{eq:rect} with parameter $b$. The chosen answer has
\[
 \del(P_s,R)\le
 11000\cdot 2^{u+v}\max\{p^{1+v/u}, b^{1+u/v}\}
\]
and the number of extra vertices is at most
\[
 9\cdot2^u\max\{p,b^{u/v}\}.
\]
\end{proposition}

\begin{proof}
Assume a nonempty domain and take $p,b\ge1$. If needed replace each parameter by its minimum with $|V|$. The resulting inequalities on the data still hold, since no array on $V$ needs a larger rectangular parameter or has more row types. Let $s_0$ be the first scale satisfying $s_0^u\ge p$, $s_0^v\ge b$. At every scale $t\ge s_0$ we have
\[
 m_t\le3p,\qquad \del(P_t,R)\le2200 t^v p\le D_t
\]
by the preceding recovery proof. The triangle inequality and \eqref{eq:compare} show that $s_0$ is admissible. Therefore the chosen $s$ is at most $s_0$.

If $s<s_0$, comparison with $s_0$ gives
\[
 \del(P_s,R)\le2(D_s+D_{s_0})+D_{s_0}\le 5D_{s_0}.
\]
The last bound holds also when $s=s_0$. The number of added vertices is at most $9s_0^u$ by \eqref{eq:admissible}. Use $s_0\le2\max\{p^{1/u},b^{1/v}\}$ to conclude.
\end{proof}

Taking $u=v=1$ proves the upper bounds of Theorem~\ref{thm:universal}. For every fixed choice there are logarithmically many trials and quadratically many comparisons in the number of trials. The integers used by the tests have logarithmic bit length in $|V|+1$ with constants depending on $u,v$. No isomorphism procedure is used to estimate distances between candidates, since they are all produced on the same input vertex set.

The argument is also useful with an externally known relation between the parameters. For example if $p$ is on the order of $b^2$, the choice $(u,v)=(2,1)$ gives $O(bp)$ error throughout that regime. One does not need the implicit constants to run the algorithm. If $p$ is known but $b$ is unknown, use scales $s$ with rectangular bound $s$, type bound the supplied $p$, $D_s=2200ps$, and record test $m_s\le3p$. The largest scale makes every ball too small to create a record. Comparison to the first $s\ge b$ gives $O(bp)$ error and $O(p)$ records. Thus either one of the two parameter bounds suffices for the product rate.

\subsection{Two incompatible presentations}

The following example bounds any procedure producing a single correction, even one with no efficiency or equivariance requirement. For integers $r\ge1$ and $d\ge1$, let $A$ be the adjacency of $r$ disjoint copies of $K_{d,d}$. On the one hand $R=0$ works with a base of maximum degree $d$. On the other hand $R=A$ works with an empty base and $2r$ row types. The rank of $A$ is $2r$, since each component contributes two independent rows on disjoint sides of the bipartition. Both presentations use zero diagonals.

A common principal submatrix on which $0$ and $A$ agree is an independent set. It contains at most $d$ vertices of each copy, and this bound is attained. Thus
\[
 \del(0,A)=rd,\qquad
 \del(P,0)+\del(P,A)\ge rd .
\]
When the same bounds $p=2r$ and $d$ are given for both explanations, one error is at least $pd/4$. Extra isolated vertices can be appended without changing the distance, at a cost of at most one additional type. This proves sharpness of the product order for arbitrarily large graphs in comparison with the parameters.

Suppose instead that an answer without any parameter input guarantees error at most $B(p,d)$ for every presentation with those bounds. It must satisfy
\begin{equation}\label{eq:tradeoff}
 B(1,d)+B(2r,0)\ge rd .
\end{equation}
Taking $r=d$ proves the quadratic lower bound as a function of $p+d+1$. More generally a bound $O(p^\alpha+(d+1)^\beta)$ with $\alpha,\beta>1$ requires
\[
 \frac1\alpha+\frac1\beta\le 1.
\]
Indeed take $r$ tending to infinity and $d=\lceil r^{\alpha/\beta}\rceil$. The left side of \eqref{eq:tradeoff} is $O(r^\alpha)$ and the right side has order $r^{1+\alpha/\beta}$. This proves the condition. The exponents of Proposition~\ref{prop:scale} lie on its boundary. The lower bound is for same-domain corrections, including reversible encodings which output such a correction. It makes no assertion about all possible transformations preserving just the isomorphism relation.

\section{Rank, repetition and identifiability}\label{sec:rank}

The matrix estimate $P$ need not satisfy the promised rank bound, even though it agrees with a genuine matrix on a large principal submatrix. In this section we give two kinds of rank control. The first is algorithmic and uses only an error bound. The second compares two genuine explanations. It gives a stronger guarantee when a presentation is already available.

\subsection{Immediate bounds and the cost of a canonical truncation}

If two matrices agree outside the rows and columns of $D$ vertices, the rank of their difference is at most $2D$. Indeed one part of the difference is supported on the specified rows and the remainder on the specified columns. Consequently if $\rk R=k_0$ and $\del(P,R)\le D$, then $\rk P\le k_0+2D$. There can still be many distinct rows in $P$. A few exceptional columns can encode all binary strings of their length.

Here is a procedure for enforcing a genuine rank upper bound without knowing $k_0$. For a matrix $M$ on $V\times V$ and a nonnegative integer $D$, minimize
\begin{equation}\label{eq:rankcut}
  f(I,J)=|I|+|J|+(2D+1)\rk M[V\setminus I,V\setminus J].
\end{equation}
At first the row and column deletions are independent. Keeping them independent makes polynomial minimization possible.

\begin{lemma}[Rank minimization]\label{lem:rankcut}
The minimizers of \eqref{eq:rankcut} have a unique pair with inclusion-minimal $I$ and inclusion-maximal $J$ simultaneously. This pair is equivariant and is computable in polynomial time over the binary field.
\end{lemma}

\begin{proof}
For row set $U$ and column set $W$, put $r(U,W)=\rk M[U,W]$. Rank is submodular under ordinary union on one side and reversed union on the other. To see this, take the matrix $[\,\mathrm{Id}\mid M\,]$, with two disjoint copies of $V$ indexing its columns. The rank of its columns indexed by $I$ from the identity and $W$ from $M$ is
\[
 |I|+r(V\setminus I,W).
\]
Projecting away the coordinates in $I$ proves the equality. The rank of a set of vectors is submodular by the dimension formula for sums and intersections of subspaces. The subtraction of $|I|$ preserves submodularity. Thus $f(I,V\setminus W)$ is submodular as a set function on the two copies, including its modular terms.

The intersection of any two minimizing sets minimizes as well, since submodularity bounds the sum of the values at their intersection and union by twice the minimum. The intersection of all minimizers is the unique least one. It corresponds to the stated pair because $W=V\setminus J$. One can find it using a polynomial submodular minimization algorithm \cite{IFF}. Compute the minimum and, for each element, the minimum when the element is required absent. The element is in the intersection exactly when this restriction raises the minimum. Matrix rank supplies a polynomial value oracle. Every permutation of the indices carries the least minimizer to the least minimizer on permuted data.
\end{proof}

Let $Q$ agree with $M$ on the principal submatrix outside $I\cup J$ for this pair, and be zero on all other entries.

\begin{theorem}[Rank-preserving correction]\label{thm:rankpres}
For every $R$ with $\del(M,R)\le D$, writing $k_0=\rk R$, the same output $Q$ satisfies
\[
 \rk Q\le k_0,\qquad
 \del(Q,R)\le 3D+(2D+1)(k_0-\rk Q).
\]
If $M$ is symmetric, so is $Q$. The procedure also preserves the property of having zero diagonal when $M$ has it.
\end{theorem}

\begin{proof}
Using a witness of size at most $D$ on both sides of \eqref{eq:rankcut} gives a value at most $2D+(2D+1)k_0$. Thus the rank of the minimizing rectangle is at most $k_0$, by integrality and the strict inequality $2D<2D+1$. The principal submatrix defining $Q$ is a submatrix of that rectangle. Also
\[
 |I|+|J|\le 2D+(2D+1)(k_0-\rk Q).
\]
Deleting the original witness together with $I\cup J$ proves the second inequality. The final zeroing is symmetric, even though the two extremal sets need not coincide.
\end{proof}

Taking $D=2200bp$ in Theorem~\ref{thm:main} gives polynomial rank-preserving recovery with error $O(bp(k_0+1))$. If every presentation under consideration has zero diagonal we first replace the diagonal of $P$ by zero. This does not increase the distance to such a presentation. The stronger error estimate when there is no drop in rank is sometimes useful. For instance, for a symmetric matrix of rank $k_0$ having more than $2D+(2D+1)k_0+D$ pairwise disjoint full-rank principal submatrices, at least one of these witnesses avoids the entire deletion set in Theorem~\ref{thm:rankpres}. The recovered rank is then exactly $k_0$.

\subsection{Ambiguity among genuine low-rank presentations}

We next distinguish the arbitrary approximation $P$ from an answer imposing the original sparsity constraint. The following elementary lemma is useful even when the set of feasible presentations is very large.

\begin{lemma}[A sparse matrix has a small cover relative to rank]\label{lem:sparserank}
Let $N$ be a matrix over a field on a common row and column domain $V$. Assume
\[
 |\{(x,y)\in I\times J:N(x,y)\ne0\}|\le a(|I|+|J|)
 \quad(I,J\subseteq V).
\]
Then its nonzero positions are covered by a set of at most $2(4a+1)\rk N$ vertices, where a vertex covers its entire row and column.
\end{lemma}

\begin{proof}
Choose an inclusion-maximal matching of nonzero positions with distinct row indices and distinct column indices, treating rows and columns as separate copies of $V$. Write the positions as $(x_i,y_i)$, $1\le i\le m$. Their row and column endpoints together cover every nonzero entry by maximality. On $[m]$ join $i\ne j$ if $N(x_i,y_j)$ or $N(x_j,y_i)$ is nonzero. For any set $L$ of indices the number of induced edges is at most $2a|L|$ by the rectangular assumption on the matched rows and columns of $L$. Repeatedly retaining one vertex of degree at most $4a$ and deleting its closed neighborhood gives an independent set of size at least $m/(4a+1)$. On the corresponding rows and columns $N$ has a diagonal submatrix with nonzero diagonal. Its rank is its order. Hence $m\le(4a+1)\rk N$ and the cover has size at most $2m$.
\end{proof}

\begin{corollary}\label{cor:ambiguity}
If $R_1,R_2$ are two presentations of the same observed matrix over a field, with rectangular error parameters $b_1,b_2$ and ranks $k_1,k_2$, then
\[
 \del(R_1,R_2)\le
 2\bigl(4(b_1+b_2)+1\bigr)(k_1+k_2).
\]
\end{corollary}

\begin{proof}
Every nonzero of $R_1-R_2$ is an error in at least one presentation, and the rank of this difference is at most $k_1+k_2$. Apply Lemma~\ref{lem:sparserank}.
\end{proof}

The union of complete bipartite graphs from Section~\ref{sec:unknown} has ambiguity $rd$ with maximum rank $2r$ and density parameter $d$. Thus the linear dependence on both rank and sparsity is necessary for a uniform comparison of genuine explanations. The estimate is exponential in neither rank. It does not give a polynomial-time way to choose a genuine explanation on arbitrary bounded-degeneracy inputs.

\subsection{Taking a majority over genuine presentations}

Suppose we have a probability distribution on a finite set of presentations $R'$ of ranks at most $k$ and rectangular parameters at most $b$. Let $P^\circ$ be the pointwise binary majority under the distribution, with ties resolved by zero. This may be the uniform distribution on an automorphism orbit. We claim that, against any fixed admissible $R$ of the same bounds,
\begin{equation}\label{eq:orbit}
 \del(P^\circ,R)\le 16(8b+1)k .
\end{equation}
To see this, put $D_0=4(8b+1)k$, which bounds $\del(R',R)$ by Corollary~\ref{cor:ambiguity}. Take a maximal family of positions where $P^\circ$ and $R$ differ whose endpoint sets are pairwise disjoint, now treating an endpoint as a vertex on the common domain. A diagonal position uses just one vertex. If there are $m$ such positions, each $R'$ disagrees with $R$ on at most $D_0$ of them. But the expected number of disagreements on this family is at least $m/2$. Therefore $m\le2D_0$. The union of the endpoints covers the whole disagreement by maximality and has size at most $4D_0$.

Taking the majority over every admissible presentation gives an equivariant estimate by existence alone. In Section~\ref{sec:maps} we show how to use just one orbit effectively once a canonizer and a presentation algorithm are available. The majority need not satisfy the rank bound. The rank-preserving truncation can be applied to \eqref{eq:orbit} with an additional factor of order $k+1$ in the worst case.

\subsection{When repetitions give exact recovery}\label{sec:exactrep}

There is an elementary way to turn a coarse approximation into an exact matrix if there are enough representatives of every type and errors do not overwhelm any one type in a row. This result does not require a bound on maximum degree. We state it with explicit margins because large type size by itself leaves a possible error concentrated on a whole star.

\begin{theorem}[Recovery by repeated columns]\label{thm:repetition}
Suppose $A,R$ are symmetric arrays, $\del(P,R)\le D$, and every equality class $C$ of rows of $R$ has size at least $10D+1$. Suppose also
\begin{equation}\label{eq:localbalance}
 e(\{x\},C)\le |C|/8\qquad(x\in V,\ C\in\mathcal C).
\end{equation}
Then $R$ is recoverable equivariantly in polynomial time from $A,P,D$.
\end{theorem}

\begin{proof}
Fix a set $X$ of at most $D$ witnesses to the deletion distance. Call $V\setminus X$ the ordinary vertices in this proof. On the full rows of $P$, join vertices at Hamming distance at most $D$. Keep for the moment just those vertices with at least $D+1$ vertices in their closed neighborhood. Each ordinary vertex is kept, since all ordinary vertices of its type lie at distance at most $D$. Every kept vertex has an ordinary neighbor, possibly itself, in its closed neighborhood.

Two ordinary rows of different types differ on an entire column class of $R$, so their $P$ distance is at least $10D+1-D>3D$. Therefore a kept vertex has a unique type represented by its ordinary neighbors. Two adjacent kept vertices have the same represented type, by using the path of at most three edges between their ordinary neighbors. The connected components of the kept graph consequently correspond bijectively to the true types, since each ordinary type is a clique and every kept vertex reaches one of them. Denote the component representing $C$ by $C'$ for the analysis. We have
\[
 C\setminus X\subseteq C'\subseteq C\cup X .
\]

Now for every $x$, including those dropped in the temporary pruning, compute the plurality of its observed entries on every component. At least $7|C|/8-D$ entries on $C'$ agree with $R(x,C)$, out of at most $|C|+D$. This is a strict majority. The resulting functions of the components, indexed by $x$, are equal precisely for equal true row types. We can thus recover the true partition of the entire vertex set. The plurality of $A(x,\cdot)$ on each exact class gives the desired entry throughout that class by \eqref{eq:localbalance}. No names need be given to the components.
\end{proof}

This theorem can use either an estimate from the sparse recovery procedure or an approximation provided by another method. For the former, a sufficient minimum multiplicity is $22000bp+1$. The constants in this criterion are not claimed optimal.

To see why \eqref{eq:localbalance} can matter, take the observed graph to be complete bipartite with two large parts $U,W$. Use the same graph as the correction with empty base. Moving one vertex from $U$ to $W$ in the correction changes only its star and leaves a forest as the new base. Both row types still have arbitrarily large size. The high-error row of the second presentation violates the balance condition. No method using only the observed graph can recover both corrections exactly.

\section{From individual choices to forbidden labeled minors}\label{sec:lists}

We turn to recognition. A hidden low-rank presentation will give a bounded collection of exceptional vertices whose incident edges in the base graph are unknown. Before treating the algebra of the presentation, we establish a separate result about finite lists. Its proof uses two structural theorems and a decidability theorem. Stating the dependence on these inputs explicitly is important for the computability assertion in Theorem~\ref{thm:exact}.

\subsection{The labeled order}

Fix a finite set $\Lambda$ of labels. A $\Lambda$-graph is a graph $G$ with one label $\lambda(x)\in\Lambda$ at each vertex. Write
\[
 (H,\mu)\minorle (G,\lambda)
\]
if there is a minor model of $H$ in $G$ with a representative of label $\mu(v)$ in the branch set for every $v\in V(H)$. A minor model consists of disjoint nonempty connected vertex sets, with at least one edge between the sets for each edge of the pattern. Extra edges are allowed. Each representative is a single vertex. Other vertices of the same branch set may have arbitrary labels.

The relation is transitive. Compose minor models by replacing each vertex in a branch set of the first by its branch set of the second, retaining the edges needed for connectivity. For the label condition follow the representative through the second model. Equivalently one may delete vertices and edges and contract an edge while retaining the label of either endpoint. To obtain a particular representative after contractions, contract a spanning tree toward that representative.

We work in the domain $\mathcal D_h$ of underlying graphs with no $K_h$ minor, for an integer $h\ge3$. We will use the following consequence of the graph minor theorem \cite{RSWQO}.

\begin{lemma}\label{lem:wqo}
For a fixed finite label set, $\minorle$ is a well-quasi-order on the labeled graphs of $\mathcal D_h$. In particular every infinite sequence contains an earlier graph that is a labeled minor of a later graph.
\end{lemma}

\begin{proof}
Here is a reduction to the uncolored theorem, included to specify the exact meaning of the labels. Choose a family of pairwise nonisomorphic $2$-connected graphs $B_\lambda$ containing $K_h$, all with the same numbers of vertices and edges. For example, take the join of $K_h$ with trees of a common large order $m$ having distinct maximum degrees between $2$ and $m-2$. These trees can be obtained by subdividing one arm of a star to reach the prescribed order. The universal vertices in the join are precisely those of the clique, so the trees can be distinguished in the joins. Fix one vertex of each $B_\lambda$ as an attachment point. Decorate each vertex of a labeled graph by a private copy of its graph $B_\lambda$, identifying just the attachment point with the vertex.

Suppose a decorated graph is a minor of another decorated graph. In the target, each private copy meets the rest only at its attachment point. A model of a $2$-connected source gadget can be confined to one side of each such separation of order one. Indeed at most one branch set contains the separating vertex. If it does, the other branch sets are connected to one another in the pattern after deleting its index, so they all lie on the same side. Trim the exceptional branch to that side, which preserves connectivity there. If no branch uses the separator, connectedness suffices. Trimming successively confines the model to the undecorated base or to one target gadget. The base is impossible because it excludes $K_h$.

The common number of vertices forces the trimmed branch sets in the target gadget to be singletons covering it, and equality of edge counts then forces equality of the gadget types. Different source gadgets are disjoint, including their distinct attachment vertices, so they occupy different target gadgets. For a source base vertex having a neighbor in the base, its branch must use the attachment point of its assigned target gadget. Otherwise its only vertex in that gadget is internal and it cannot reach a different assigned gadget for the required base edge. Keeping the base portions of these branches gives connected sets containing the required representatives. An edge between two such branches can be witnessed in the base, since no two branches rooted in different target gadgets can both enter the interior of the same private gadget. For an isolated source base vertex use the reserved target attachment point, which is unavailable to every other source branch. This recovers the labeled minor.

Apply the ordinary graph minor theorem to an infinite sequence of decorated graphs. The implication just proved gives a comparable pair in the original sequence.
\end{proof}

\subsection{A finite choice problem}

Let $\Omega$ be a nonempty finite alphabet of final labels. Let $\mathcal B$ be a finite collection of forbidden $\Omega$-labeled minors. A list assignment is a map
\[
 L:V(G)\to\Lambda=2^\Omega\setminus\{\varnothing\}.
\]
The instance $(G,L)$ is feasible if there is a function $\lambda:V(G)\to\Omega$ with $\lambda(x)\in L(x)$ such that $(G,\lambda)$ avoids $\mathcal B$ in the labeled minor order. Each label of a list instance is the \emph{whole list}, and the representative condition on list instances requires equality of lists.

\begin{lemma}\label{lem:down}
Feasibility is downward closed for the list-labeled minor order.
\end{lemma}

\begin{proof}
In a list-labeled minor model choose one representative of the required list in each branch. Read the final label at that representative in a feasible choice on the larger graph. These are legal choices on the smaller graph and exhibit the latter as a final-label minor. An obstruction there would contradict transitivity.
\end{proof}

By Lemmas~\ref{lem:wqo} and \ref{lem:down}, on $\mathcal D_h$ there is a finite family of list-labeled obstructions to feasibility. For instance one can take the minimal infeasible elements up to isomorphism. This argument has no stopping rule for an enumeration of them. Computing such a family is the main issue of the next sections.

\begin{theorem}[Effective elimination of lists]\label{thm:eliminate}
There is an algorithm taking $h,\Omega,\mathcal B$ and returning a finite set $\mathcal O$ of $\Lambda$-labeled graphs such that for every $G\in\mathcal D_h$
\[
 (G,L)\text{ is feasible}\quad\Longleftrightarrow\quad
 (O,\nu)\not\minorle (G,L)\ \text{for all }(O,\nu)\in\mathcal O.
\]
The entire preprocessing, including the sizes of the output graphs, is bounded by a computable function of its finite input. After preprocessing, a choice on a feasible instance can be found using at most $|\Omega||V(G)|$ additional tests for avoiding $\mathcal O$.
\end{theorem}

The proof gives a general form of a useful distinction. An unrestricted assignment of one of several colors to each vertex can encode hard coloring problems. The hypothesis here is that forbidden configurations are minor models with one prescribed representative per branch. For example, requiring two colors never to occur at the ends of an edge by forbidding a labeled $K_2$ \emph{minor} also forbids the two colors from appearing at the ends of any path between distinct representatives. Ordinary proper coloring cannot be substituted for this condition in the theorem.

\subsection{The closure condition}

Maintain a finite family $\mathcal O$ of list-labeled graphs already proved infeasible, initially empty. Write $\mathcal A(\mathcal O)$ for the labeled graphs in $\mathcal D_h$ avoiding every member of $\mathcal O$. This is a downward-closed relaxation of feasibility. There are two possible ways to improve it.

\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=3em]
\item A graph in $\mathcal A(\mathcal O)$ has singleton lists everywhere and its resulting $\Omega$-graph contains a member of $\mathcal B$.
\item A graph $(G,L)$ in $\mathcal A(\mathcal O)$ has a vertex $x$ with $|L(x)|\ge2$ for which every replacement of $L(x)$ by a singleton $\{\omega\}$ with $\omega\in L(x)$ leaves $\mathcal A(\mathcal O)$.
\end{enumerate}

In (B) the underlying graph has not changed. Thus each replacement has introduced a known list-labeled obstruction. We do not demand that these obstructions are identical for the different choices. Both kinds of witness are genuinely infeasible. In case (B) any feasible choice on the original graph would survive the restriction to its own value at $x$, contradicting the necessary tests.

\begin{lemma}[Sufficiency of closure]\label{lem:closure}
If no witness of (A) or (B) exists, the relaxation $\mathcal A(\mathcal O)$ equals feasibility on $\mathcal D_h$.
\end{lemma}

\begin{proof}
Start with a member of the relaxation. If a list is nonsingleton, choose that vertex and try its allowed singleton values. Absence of (B) ensures that one keeps the instance in the relaxation. Fix such a value and repeat. There are at most $|V(G)|$ stages. The resulting singleton instance avoids $\mathcal B$ by absence of (A). Its choices respect all original lists. The reverse implication is Lemma~\ref{lem:down} applied to the infeasible obstructions.
\end{proof}

For the proof of Theorem~\ref{thm:eliminate}, we must decide the existence of a witness to each failure of closure. The quantification is over all finite graphs with an excluded minor, with no input size bound. A direct use of monadic second-order satisfiability on this class would be unwarranted. Instead we show that one can move a witness to a computably bounded treewidth domain. We retain only the positive models certifying its failure and a bounded number of specified labels.

\section{Preserving finitely many positive models}\label{sec:folio}

We give the structural input and its reduction to the form used here. The roots in a rooted graph are distinct specified vertices with unique names. A rooted topological model sends each present root of the pattern to the host root with that name. It maps distinct pattern vertices to distinct vertices and distinct edges to paths with pairwise disjoint interiors avoiding the images of all pattern vertices. Including all the host roots as named pattern vertices prevents any root from being used internally on a path.

\subsection{A bounded-treewidth induced subgraph}

For a positive integer $\delta$, the rooted topological $\delta$-folio records the rooted topological patterns of detail at most $\delta$ that occur. We use detail $|E(P)|+\operatorname{is}(P)$, where $\operatorname{is}(P)$ counts isolated vertices. It is enough here to preserve the answers for simple patterns using all roots.

\begin{fact}[Rooted folio reduction]\label{fact:folio}
There is a computable function $w(r,\delta)$ with the following property. Every graph $G$ with $r$ named roots has an induced subgraph $G_0$ containing those roots, of treewidth at most $w(r,\delta)$, on which all the above answers of detail at most $\delta$ agree with their answers on $G$.
\end{fact}

For clarity, this is the irrelevant-vertex consequence of the structural and folio lemmas of Fomin, Lokshtanov, Panolan, Saurabh and Zehavi \cite{FLPSZ}. In the full version see Lemmas~3.1, 4.1 and 6.1 and the alternatives used in the proof of Lemma~8.1. Increase the folio parameter to $\delta'=\max(1,r,\delta)$, so the root bound $r\le16(\delta')^2$ is met. With the wall and clique thresholds from those lemmas one has either bounded treewidth or a nonroot vertex whose removal preserves the extended folio. The ordinary rooted folio is included by using the empty extra edge set at the roots. Repeated deletion gives Fact~\ref{fact:folio}. The same deduction of a bounded-treewidth induced subgraph from these lemmas appears in the proof of \cite[Lemma~A.3]{BCKP}, there applied to truncated separation profiles. We need the preservation of the rooted patterns during deletion. A small abstract representative of the folio, with no subgraph relation to $G$, would not suffice for the negative tests below.

\subsection{Fixing several models without fixing all their paths}

Here and below a positive test means the requirement that a specified labeled minor is present. We will have several such tests on the same graph with possibly different labelings. Models required by different tests may overlap freely.

\begin{lemma}[Simultaneous witnesses]\label{lem:simultaneous}
Let $G$ carry labelings $\lambda_1,\ldots,\lambda_s$, and let $Z$ be a set of at most $z$ prescribed vertices. Suppose that $(H_j,\mu_j)\minorle (G,\lambda_j)$ for $1\le j\le s$. There is an induced subgraph $G_0$ containing $Z$ on which all these statements still hold with the restricted labelings, and
\[
 \tw(G_0)\le W\bigl(z,(|V(H_j)|,|E(H_j)|)_{j=1}^s\bigr)
\]
for a computable function $W$.
\end{lemma}

\begin{proof}
Fix one witnessing model for each test. In the $j$-th model mark a representative with the required label in each branch and the endpoints of one chosen edge per required adjacency. Put all marked vertices and $Z$ into a set of roots $D$. Writing $v_j=|V(H_j)|$, $e_j=|E(H_j)|$, we have
\[
 |D|\le r_0=z+\sum_{j=1}^s(v_j+2e_j).
\]
Give the actual vertices of $D$ distinct names, irrespective of overlaps among the models.

Consider one model. In each branch keep a minimal tree joining its marked vertices for this test, with the single-vertex tree allowed. Retain all vertices of $D$ on this tree and all vertices of tree degree at least three. Suppress the remaining degree-two vertices. There are no unmarked leaves by minimality. The resulting abstract tree with named roots is a topological pattern realized in the branch. The number of vertices of degree at least three in a tree with at least two leaves is at most its number of leaves minus two, by summing degrees. Thus over all branches there are at most $v_j+2e_j$ such vertices besides the roots. Every terminal for this model is already in $D$.

Join the resulting abstract trees by the required interbranch edges between their marked endpoints. Include every root of $D$ missing from this pattern as an isolated vertex. This produces a simple rooted graph. There is at most one interbranch edge for a given pair of distinct branches, and within a branch we used a tree. The original model gives a rooted topological model, because all roots lying along the retained paths were explicitly kept. There are at most $r_0+v_j+2e_j$ vertices and at most that number plus $e_j$ edges. For example detail at most $2(r_0+v_j+2e_j)+e_j$ suffices.

Apply Fact~\ref{fact:folio} once with a detail bound covering each of these patterns. Take the maximum over possible numbers of roots up to $r_0$ to obtain a computable bound. In the resulting induced subgraph every pattern still has a rooted topological model. Its branch trees can be expanded into connected sets. If a former interbranch edge has become a longer path, absorb all internal vertices into one incident branch, leaving an edge across. Different such paths have disjoint interiors, so these choices preserve disjointness. The representatives have their original labels, since they are the same named roots. This yields the desired labeled minor models. The empty collection of tests can be handled by taking the subgraph on $Z$.
\end{proof}

Observe that the roots are chosen from the witnesses, with no attempt to define them canonically. Fact~\ref{fact:folio} is used here to bound the treewidth of \emph{some} example in a satisfiability test. The algorithm will not be given the original witness or the set $D$. A different labeling for each test causes no difficulty because we only keep a bounded number of representatives for each, and the new models require no label restrictions on their internal paths.

\subsection{The stopping test}

We use decidability of finite monadic second-order satisfiability at bounded treewidth, as in \cite[Theorems~2.3 and 2.6]{AGK}. The treewidth bound is an input to this decidability procedure. One can quantify finitely many unary predicates by using set variables and requiring them to partition the vertices. For each finite labeled pattern $H$, its model is expressed by one nonempty vertex set per branch, disjointness, connectedness, interbranch edges and the existence of a representative with the required predicate. Connectedness of a set is expressed by requiring an edge across every partition of that set into two nonempty parts. Avoidance of a finite family is therefore expressible by negation and conjunction. These uses require only vertex-set quantification.

For test (A), select one member of the finite family $\mathcal B$. A candidate graph has all lists singleton, belongs to $\mathcal D_h$, avoids $\mathcal O$, and contains that final labeled minor. If such a witness exists, Lemma~\ref{lem:simultaneous} with $z=0$ and one positive test gives an induced witness of bounded treewidth. Restricting to an induced subgraph preserves singleton lists, clique-minor exclusion and avoidance of $\mathcal O$. Test the corresponding monadic second-order sentence at that width for each member of $\mathcal B$.

For test (B), fix a possible nonsingleton list $L_0$ at a distinguished vertex $x$. For each $\omega\in L_0$ choose a member $O_\omega$ of $\mathcal O$ to occur after that replacement. There are finitely many choices of the tuple. Require the original labeling to avoid $\mathcal O$ and to belong to the domain, and require each positive model using the appropriate relabeling of $x$. This is a monadic second-order sentence. In a label predicate evaluated after a replacement, use the new label when the variable equals $x$ and its original predicate otherwise. If such a witness exists, Lemma~\ref{lem:simultaneous} with $Z=\{x\}$ and one positive test per $\omega$ preserves all the positive models. Since $x$ is retained, restriction commutes with each replacement. The negative tests hold on the induced subgraph by transitivity of the labeled minor order. This supplies a computable width bound for each sentence.

These tests determine existence, even though $\mathcal O$ is only the current finite approximation. If a test is positive, an actual finite graph satisfying it can be obtained by enumerating finite list-labeled graphs and checking the stated conditions by finite exhaustive tests. The enumeration is performed only after existence has been decided. In particular failure to find an example up to a chosen size is never treated as evidence of closure.

\begin{proof}[Proof of Theorem~\ref{thm:eliminate}]
Run both stopping tests. If neither finds a failure of closure, return $\mathcal O$. Otherwise add one witness graph to $\mathcal O$ and repeat. Every added graph is infeasible by the proof of Lemma~\ref{lem:closure} and the argument preceding it. It belongs to the old relaxation, so no earlier added graph is a labeled minor of it. Lemma~\ref{lem:wqo} precludes an infinite run. At termination Lemma~\ref{lem:closure} gives the equivalence and the asserted bound on the number of additional tests to find a choice.

All steps consist of effective finite constructions, decidable satisfiability tests with computed width bounds, and enumerations whose termination follows from a prior positive decision. Fixing any effective ordering in these computations gives a total algorithm on finite parameter inputs. Its running time as a function of that input is computably bounded, for example by running it on every encoding up to the given input length. This argument needs no explicit rate of growth for bad sequences in the well-quasi-order.
\end{proof}

The two stages in this proof have different roles. A computable width bound for a witness to the failure of the \emph{current} tests is sufficient. We never assumed a width bound on all minimal obstructions to the final problem. In particular, the tuple of previously found obstructions can grow during the computation. The width bound is recomputed using that actual tuple. This is the feature that makes a finite but initially unknown obstruction family usable with computable parameter dependence.

\section{Choosing the neighborhoods of a bounded set}\label{sec:apices}

Let $J$ be a fixed graph on the ordered vertex set $[a]$. For a graph $G$ disjoint from $[a]$, let $\omega(x)\subseteq[a]$ specify the neighbors of $x\in V(G)$ in $J$. Write
\[
 J\oplus_\omega G
\]
for the graph consisting of $J$, $G$, and exactly those incidences. A list at a vertex of $G$ is a nonempty subset of $2^{[a]}$. We seek choices of neighborhoods making the extension a member of $\operatorname{Ex}(\mathcal F)$. In this section $G$ denotes the graph remaining after the $a$ vertices have been set aside. The graph $J$ need have no particular internal structure.

\subsection{A bounded witness for a forbidden extension}

For fixed choices the alphabet is $\Omega=2^{[a]}$. We first describe a finite obstruction list on this alphabet, before applying Theorem~\ref{thm:eliminate}. A useful monotonicity holds with the names of the extra vertices kept fixed.

\begin{lemma}\label{lem:extensionminor}
If $(G',\omega')\minorle(G,\omega)$ in the labeled order, then $J\oplus_{\omega'} G'$ is a minor of $J\oplus_\omega G$ with the vertices of $J$ as singleton branch sets.
\end{lemma}

\begin{proof}
Use the given model on the base. Every required adjacency to $J$ is supplied by the representative of its branch with the prescribed label. Additional edges can be discarded. The edges of $J$ are already present.
\end{proof}

\begin{lemma}[Finite patterns for a fixed assignment]\label{lem:fixedextension}
Given $a,J,\mathcal F$, one can compute a finite list $\mathcal B$ of $\Omega$-labeled graphs such that
\[
 J\oplus_\omega G\in\operatorname{Ex}(\mathcal F)
 \quad\Longleftrightarrow\quad
 (G,\omega)\ \text{avoids }\mathcal B
\]
on all graphs $G$.
\end{lemma}

\begin{proof}
Fix one forbidden graph $K\in\mathcal F$ with $v$ vertices and $e$ edges. Suppose its minor model is present in the extension. Select a single interbranch edge for each edge of $K$. In each branch mark the endpoints of these selected edges lying in the branch. If there are none, mark one arbitrary vertex of the branch. There are at most $t=2e+v$ marked vertices in total. Replace each branch by a minimal tree spanning its marks. All its leaves are marked, counting a single-vertex tree separately. Any tree vertex has degree at most $t$ in this forest. Each component reached by a distinct incident edge contains a mark.

Retain as distinguished vertices of the trees all the marks, all vertices in $J$ that occur in the trees, and every base neighbor of one of these $J$ vertices by a tree edge. Retain also every tree vertex of degree at least three. At most $t$ vertices of the latter kind occur, by the leaf bound for trees. The number of distinguished \emph{base} vertices is at most
\[
 t+at+t=(a+2)t.
\]
Remaining vertices of the trees are unmarked degree-two base vertices. Suppress them by contracting tree edges in the base, keeping the distinguished endpoints of each segment distinct. Every edge of a tree incident to a vertex of $J$ already has both endpoints distinguished. Consequently no contraction into $J$ is required, even for a segment lying between two such vertices. Keep just the base edges needed by the selected model, and give each surviving base vertex its original neighborhood label. The contractions into it constitute a labeled minor model in the original base.

The smaller extension still has all the selected interbranch edges, since their endpoints were marked. It also has every needed edge between $J$ and the base, because the original base endpoints of those incidences were retained. Thus it contains $K$ as a minor. This proves that whenever the extension fails the test, a labeled minor on at most $(a+2)(2e+v)$ base vertices already fails for this $K$. The empty labeled base is allowed, covering an obstruction housed entirely in $J$.

Enumerate all labeled graphs up to the stated bound for each $K$, adding those whose extension contains $K$. This is effective by finite model enumeration. The argument proves necessity of avoiding this family, and Lemma~\ref{lem:extensionminor} proves the converse.
\end{proof}

The attachment labels specify exact neighborhoods, even though the model can discard edges. This is why retaining the original decorated vertex at an end of a contracted segment is useful. Changing its label to a union over the segment would not produce a representative with the required label in the smaller model.

\begin{theorem}[List extension by an ordered graph]\label{thm:extend}
From $J,\mathcal F$ one can compute a finite collection of forbidden list-labeled minors describing exactly the base graphs whose lists admit a choice with $J\oplus_\omega G\in\operatorname{Ex}(\mathcal F)$, by avoidance of the collection. One may separately require that the base graph belong to $\mathcal D_h$, where
\[
 h=\max\bigl(3,\max_{K\in\mathcal F}|V(K)|\bigr).
\]
On $\mathcal D_h$ a feasible choice can be found in time $f(J,\mathcal F)(|V(G)|+1)^{O(1)}$ with computable $f$.
\end{theorem}

\begin{proof}
Any feasible base belongs to $\mathcal D_h$, since a $K_h$ minor contains every graph on at most $h$ vertices as a minor. Apply Lemma~\ref{lem:fixedextension} and then Theorem~\ref{thm:eliminate}. To cover graphs outside the domain add all labelings of $K_h$ to the forbidden list. Existence of an uncolored $K_h$ model implies existence of a model carrying one of those labelings, by choosing one representative per branch. This describes feasibility on all graphs. The algorithmic assertion follows from Lemma~\ref{lem:closure} and the labeled minor test in Section~\ref{sec:logic}.
\end{proof}

\subsection{Several simultaneous extensions}

The same proof allows several graphs $J_1,\ldots,J_m$ on different ordered vertex sets. At each vertex let a list prescribe permitted \emph{tuples} of neighborhoods, one for each graph. The task is to make the choices so that each of the $m$ extensions avoids its own finite family $\mathcal F_j$. The base graph is the same for every extension. Individual lists need not factor into products.

Use the alphabet
\[
 \Omega=\prod_{j=1}^m 2^{V(J_j)}.
\]
For each obstruction from Lemma~\ref{lem:fixedextension} in coordinate $j$ take every refinement of its labels by entries in the other coordinates. If an obstruction occurs after projection onto coordinate $j$, the representatives in that model choose one such refinement. The converse follows by forgetting the other coordinates. The union of the refined lists therefore describes all failures of the final choices. With $h$ large enough for the common base, Theorem~\ref{thm:eliminate} applies again. This gives a computable preprocessing bound in the finite description, including the number of extensions.

One can also carry a finite immutable color at every vertex by incorporating it in its final labels and allowing only the corresponding slice in the list. If a neighborhood has several possible explanations that must satisfy a joint condition at that vertex, keep those explanations in the final alphabet and project to the appropriate neighborhood for the forbidden tests. These options concern conditions local to an individual choice. A relation between arbitrary choices at two adjacent base vertices would require further justification.

\section{Logical tests on the host graph}\label{sec:logic}

The treewidth argument was confined to finding a finite list of tests. Evaluating these tests on the actual instance is a separate task. Our host will be a graph $H$ excluding a clique of parameter-bounded size as a minor. It can have arbitrarily large treewidth. We will also have a tuple of vertex variables $\bar x=(x_1,\ldots,x_a)$, possibly empty, naming a set $X$. The base on which the tests are applied is $H-X$. The finite label at a remaining vertex $y$ will be specified by first-order formulas in $y,\bar x$ on a colored $H$.

\subsection{The disjoint-paths language}

We use the following form of the theorem of Schirrmacher, Siebertz, Stamoulis, Thilikos and Vigny \cite[Theorem~1.1]{SSSTV}. In the language $\FOdp$, in addition to first-order predicates one has atoms
\[
 \dpred_t[(u_1,v_1),\ldots,(u_t,v_t)].
\]
They assert the existence of pairwise vertex-disjoint paths with the specified endpoints. We use the convention of \cite[Section~2]{SSSTV} allowing $u_i=v_i$, in which case the corresponding path is the singleton vertex. Although a family of such paths is a global graph object, the predicate mentions only a bounded set of endpoints.

\begin{fact}[Model checking]\label{fact:dp}
Given a graph with unary vertex colors, excluding a fixed graph $L$ as a topological minor, one can decide an existential closure of an $\FOdp$ formula $\phi$ in time $f(L,\phi)(n+1)^3$ with computable dependence on $L$ and $\phi$.
\end{fact}

A host excluding $K_s$ as a minor excludes it as a topological minor. Unary colors here can describe a finite template, a recovered row class or membership in a list category. If several unary predicates overlap, use their truth-value tuple as a single color and express the original predicates by disjunctions. The number of predicates in the formulas below is bounded by the parameters.

\begin{lemma}[Models outside named vertices]\label{lem:logicalmodel}
For each fixed labeled graph $(K,\mu)$ there is an effectively constructible $\FOdp$ formula expressing that $(K,\mu)$ is a labeled minor of $H-X$, when each label predicate on $H-X$ is first-order definable with $\bar x$ as parameters. The formula size depends only on the pattern, the number of variables in $\bar x$, and the label formulas.
\end{lemma}

\begin{proof}
For every branch guess one representative satisfying the required label, as well as the endpoints for the selected edges between branches. Require all guessed vertices to be outside $X$, and require the selected edges in $H$. Endpoints belonging to one branch may coincide, including with its representative. Enumerate the finitely many equality patterns inside branches and forbid coincidences between different branches.

Within each branch a minimal tree joining these terminals has no other leaves. Suppressing nonterminal degree-two vertices leaves a bounded tree shape, since the number of branch points is at most the number of terminals for a nonsingleton tree. Guess one such shape for each branch, and name all its nodes, including the additional branch points. Require distinctness according to the shape and disjointness across branches and from $X$. A branch with only one terminal uses a single node.

A segment between two named tree nodes must be realized by a path whose interior avoids every named node and $X$, and whose interior is disjoint from the interiors of all other segments. Enumerate the following cases for each segment with endpoints $u,v$.
\begin{enumerate}[label=(\roman*)]
\item Use a direct edge $uv$.
\item Guess one interior vertex $p$ and require the edges $up,pv$.
\item Guess two distinct interior vertices $p,q$ and require the edges $up,qv$. The path from $p$ to $q$ will be requested in a joint paths atom.
\end{enumerate}
All interior vertices named at this point are distinct between segments and avoid the tree nodes and $X$. In a single atom request all the pairs of case (iii), reserve the single interiors of case (ii) by trivial paths, and reserve every distinct named tree node and every member of $X$ by trivial paths. If there are no requests the empty condition is true. This common test prevents unrelated branches from sharing a vertex. It allows several tree edges to be incident with one branch point, because only their interiors enter the nontrivial paths test.

If a minor model exists, the chosen trees give one of the enumerated shapes and all these requests can be met. Conversely, the edge conditions and the joint paths supply the required connected branch sets, and the representatives certify their labels. Additional adjacencies in the graph cause no problem. Taking the finite disjunction over choices proves the lemma.
\end{proof}

For an uncolored minor the representative predicate can be the tautology. For an empty pattern the test is true. Taking the negation of each test in a finite collection expresses its avoidance. In particular Theorem~\ref{thm:extend} gives a formula deciding whether lists specified using $\bar x$ can be extended, although a labeling of the entire base involves an unbounded number of choices. The monadic second-order argument was used to compute this finite family, and is absent from the formula evaluated on $H$.

\subsection{Recovering witnesses}

If the existential formula over $\bar x$ holds, one can recover a satisfying tuple by successive pinning. With a successful prefix fixed, give each pinned vertex a private unary predicate and try candidates for the next variable using an additional predicate. A successful prefix of length less than $a$ has a successful extension. At most $an$ calls suffice. The formulas use only a parameter-bounded number of extra predicates. This procedure may use input order when choosing an actual witness.

After the tuple is fixed, compute the lists explicitly. To choose an attachment at one vertex, restrict its list to a singleton and test avoidance of the final obstruction list with the new lists as unary predicates. Lemma~\ref{lem:closure} guarantees a successful choice at every stage of a feasible instance. Color changes do not affect the excluded-minor property of the host. This proves the running-time assertion left in Theorem~\ref{thm:extend} and will provide the output labels in recognition. One can use the whole host with the pinned tuple excluded, or pass directly to the induced base graph now that $X$ is known.

\subsection{Checking the host before invoking the logic}

On an arbitrary input we need an effective test that a graph has no $K_s$ minor before calling Fact~\ref{fact:dp}. We record one way to obtain it using the topological-minor algorithms of \cite{FLPSZ}, in addition to the classical fixed-minor algorithm \cite{RSPaths}. A fixed ordinary minor model of a graph $K$ is equivalently a topological model of one of a computable finite set of graphs. For each vertex choose a tree joining the selected endpoints of its incident pattern edges. Keep the chosen endpoints, suppress other degree-two vertices and discard unneeded leaves. Keep at least one vertex for an isolated branch. There are only boundedly many resulting trees since the number of selected endpoints is bounded by the degree, or one at an isolated branch. Connect the trees by the chosen edges. Enumerate all such graphs, with endpoint repetitions allowed inside a branch. A subdivision of any one of them gives the ordinary model by absorbing the internal portions of connecting paths into incident branches.

The topological minor deletion algorithm of \cite{FLPSZ} with zero deletions tests avoidance of a finite family with computable parameter dependence. This supplies the preliminary test even if the host is outside every fixed proper minor-closed class being considered. We apply the same observation when checking the final returned decomposition. This avoids assuming the promise of the logical theorem on a graph that has not yet passed a structural test.

\section{Recognizing a hidden template exactly}\label{sec:recognition}

We now give the reduction from the observed graph. It is convenient to start with a finite set of available symmetric binary tables. Each table $B$ is indexed by a finite label set $\Gamma_B$. For each vertex $y$ the input may give a subset $C_B(y)\subseteq\Gamma_B$ of allowed labels. The condition for a labeling $z$ is that the simple graph with off-diagonal adjacency
\begin{equation}\label{eq:desired}
 A(x,y)+B(z_x,z_y)\quad(x\ne y)
\end{equation}
belong to $\operatorname{Ex}(\mathcal F)$. We include the diagonal $B(z_y,z_y)$ in the recovered hidden matrix even when the simple graph ignores it. Requiring $B(z_y,z_y)=0$ amounts to eliminating labels with a nonzero self-entry. Empty input lists give an immediate failure for the table in question.

\subsection{Bounding the density}

For $h=\max(3,\max_{K\in\mathcal F}|V(K)|)$, every valid base excludes $K_h$. A crude explicit density bound suffices.

\begin{lemma}\label{lem:density}
Every simple graph excluding $K_h$ as a minor satisfies \eqref{eq:hereditary} with $d=2^h$.
\end{lemma}

\begin{proof}
We show by induction for $h\ge2$ that a graph on $n>0$ vertices with at least $2^h n$ edges has a $K_h$ minor. The base case follows from existence of an edge. Among minors satisfying this inequality choose one with the fewest positive number of vertices. It has at least two vertices. Contracting any edge loses one edge and as many additional edges as there are common neighbors of its endpoints, after simplification. It must lose strictly more than $2^h$ edges by minimality. Thus each edge has at least $2^h$ common neighbors.

The subgraph induced by the neighbors of any nonisolated vertex has minimum degree at least $2^h$, and hence at least $2^{h-1}$ times as many edges as vertices. By induction it contains a $K_{h-1}$ minor. The central vertex is adjacent to every branch set and gives the last branch. Applying the contrapositive to all induced subgraphs proves the lemma.
\end{proof}

Let $p$ be the largest table size, increased to at least one. Use $b=2^{h+1}+1$ and put $D=2200bp$. Compute the matrix $P$ of Theorem~\ref{thm:main} on $A$. The host $H$ is the graph on the original vertices with off-diagonal adjacency $A+P$. No new vertices are needed in this part of the algorithm.

Every valid presentation forces the bounds
\begin{equation}\label{eq:preliminary}
 \rk P\le p+2D,\qquad H\text{ excludes }K_{h+D}\text{ as a minor}.
\end{equation}
For the rank bound use $\rk R\le p$ and the rank of a row-and-column error. For the minor bound, take a set $X$ of at most $D$ vertices witnessing $\del(P,R)\le D$. Then $H-X$ is an induced subgraph of the valid base, and the minor argument in Proposition~\ref{prop:structural} applies. Check both conditions, using Section~\ref{sec:logic} for the second, and reject if either fails.

After these tests there are at most $2^{p+2D}$ distinct rows in $P$. Give the vertices their $P$ row types as distinct unary colors, in any order for this decision problem. Write $c(y)$ for the resulting color and $T$ for the symmetric table of $P$ on these colors. The original adjacency is definable from the host by
\begin{equation}\label{eq:readA}
 A(y,z)=H(y,z)+T(c(y),c(z))\quad(y\ne z).
\end{equation}
Here $H(y,z)$ denotes the bit of the host edge. With a fixed table and a finite palette, the formula for $A(y,z)=1$ is a disjunction over color pairs choosing the edge predicate or its negation. No extra graph relation on the host is needed. The diagonal of $P$ is included in $T$, which ensures the same formula for two different vertices of one color.

For the bounded-rank version one can use Theorem~\ref{thm:rankpres} to reduce the palette instead. If $k$ is the rank bound, the matrix $Q$ there has at most $2^k$ row types on every positive instance. Replace $P$ by $Q$, raise the deletion budget to $3D+(2D+1)k$, and reject whenever $\rk Q>k$. These changes keep all subsequent arguments valid. The larger palette in \eqref{eq:preliminary} is sufficient for computability.

\subsection{Naming the exceptional vertices}

Choose a table $B$ and a length $0\le a\le D$. Introduce distinct existential variables $\bar x=(x_1,\ldots,x_a)$. Put $X=\{x_1,\ldots,x_a\}$ and $W=V\setminus X$. Choose labels $z_{x_i}\in\Gamma_B$, and check that they are allowed at the named vertices. Here choices from parameter-bounded finite sets denote finite disjunctions. The tuple $\bar x$ will be handled by existential quantification on $H$.

For every recovered color $c$ choose a subset $U_c\subseteq\Gamma_B$ of allowed labels for its occurrences in $W$. Impose the finite tests
\begin{equation}\label{eq:pairing}
 B(u,v)=T(c,c')\qquad
 (u\in U_c,\ v\in U_{c'},\ c,c'\text{ any colors}).
\end{equation}
This includes $c=c'$ and $u=v$. For each remaining $y$ require that $U_{c(y)}\cap C_B(y)$ be nonempty. An absent color may be given an empty set. All these requirements can be checked by the finite choices and first-order predicates. The input lists $C_B(y)$ can be represented by unary colors as well.

\begin{lemma}[Products on the remaining graph]\label{lem:pairing}
The disjunction over the sets $U_c$ captures exactly all labelings on $W$ with $z_y\in C_B(y)$ for which $B(z_y,z_{y'})=P(y,y')$ on \emph{all} of $W\times W$.
\end{lemma}

\begin{proof}
Any assignment taking labels from the indicated intersections satisfies the equality by \eqref{eq:pairing}. Conversely, for an assignment with this equality take $U_c$ to be the set of labels actually used on the vertices of color $c$ in $W$. Any two labels in the product occur on a pair of vertices of the required colors. When both the color and label agree one may take the same vertex twice, using the diagonal equality. This verifies every test.
\end{proof}

The diagonal in the recovery theorem has a logical role here. If we had equality only for distinct vertices, a label used at a single vertex of a color could have a self-entry inconsistent with the recovered table. The product test with repeated labels could then eliminate a valid assignment. We avoid this issue by including the diagonal throughout the approximation.

\subsection{Removing the remaining dependence between choices}

Guess the simple graph $J$ on $[a]$ induced in the desired base by the ordered exceptional vertices. Check each bit by \eqref{eq:desired} and \eqref{eq:readA}. For $y\in W$ and $v\in U_{c(y)}\cap C_B(y)$ define
\[
 \omega_y(v)=
 \{i\in[a]: A(y,x_i)+B(v,z_{x_i})=1\}.
\]
Use the nonempty list
\begin{equation}\label{eq:attachment}
 L(y)=\{\omega_y(v):v\in U_{c(y)}\cap C_B(y)\}.
\end{equation}
When two labels give the same neighborhood, it suffices to remember that one of them is possible. Each predicate for the precise value of this list is first-order definable on the host with parameters $\bar x$. One can check for each subset of $[a]$ whether a label produces exactly that subset, and conjoin the positive and negative assertions for a specified list. The number of disjuncts may be very large in $a$, but it has no dependence on the number of unnamed vertices.

\begin{lemma}[Reduction to an attachment problem]\label{lem:reduction}
For fixed choices passing the checks above and a fixed tuple, a valid completion respecting those choices exists if and only if \eqref{eq:attachment} permits an extension of $H[W]$ by $J$ in $\operatorname{Ex}(\mathcal F)$.
\end{lemma}

\begin{proof}
For a completion the induced base on $W$ has adjacency $A+P$ off the diagonal by Lemma~\ref{lem:pairing}. The base on $X$ is $J$. Its cross edges give exactly one member of the list at each $y$. This yields an extension. Conversely, choose for each vertex a preimage label of its selected neighborhood in \eqref{eq:attachment}. These choices can be made independently, because \eqref{eq:pairing} already forces all within-$W$ products. The resulting matrix describes exactly the proposed extension on all three kinds of pairs. It is a valid completion.
\end{proof}

Apply Theorem~\ref{thm:extend} to the finite choices of $J$ and $\mathcal F$. Using Lemma~\ref{lem:logicalmodel}, require that none of the resulting list-labeled obstructions is a minor on the host outside $\bar x$. This includes, or can be supplemented by, exclusion of $K_h$ on that base. Conjoin the tuple checks and take the disjunction over the finite choices. Use Fact~\ref{fact:dp} on $H$, which has passed \eqref{eq:preliminary}. The number of variables, colors, logical connectives and endpoint pairs in all these formulas has a computable bound in the finite parameters.

\begin{proof}[Proof of Theorem~\ref{thm:exact} for templates]
A genuine presentation passes the preliminary tests. Choose a witnessing set for the deletion distance to its hidden correction and list that set in some order. The true labels on it, the true table, the labels actually used outside it and the actual graph induced on it pass the finite checks. The real cross neighborhoods prove feasibility, so the resulting formula accepts. Conversely any successful branch supplies a tuple and feasible lists. Recover them by the pinning and restriction procedures of Section~\ref{sec:logic}. Lift the chosen neighborhoods to individual labels by Lemma~\ref{lem:reduction}, producing the required decomposition. This proves soundness even if the preliminary host bears little relation to any sparse presentation on a negative input.

The integer and matrix operations, template comparisons, and graph construction have polynomial input cost with an absolute exponent, times computable parameter functions. The preprocessing of obstructions terminates effectively by Theorem~\ref{thm:eliminate}. The tests on the arbitrary input prior to the logical step use the effective minor test of Section~\ref{sec:logic}. All subsequent model checking is on a host with the validated exclusion or its induced subgraphs. The polynomial number of calls for finding vertices and labels adds only an absolute power of the input size. In particular no factor $n^a$ arises from choosing the tuple. This proves the claimed computable bound.
\end{proof}

\subsection{Binary rank and other template constraints}

A bound of $p$ on row types is handled by taking all symmetric tables on $[p]$, allowing unused labels. For rank there is a smaller description than enumerating arbitrary binary tables on $2^k$ elements.

\begin{lemma}[Forms realizing the rank constraint]\label{lem:form}
A symmetric matrix $R$ on $V$ over $\Ftwo$ has rank at most $k$ if and only if there are vectors $z_x\in\Ftwo^k$ and a symmetric $k$ by $k$ matrix $B_0$ with
\[
 R(x,y)=z_x^{\mathsf T}B_0 z_y .
\]
A zero diagonal is equivalent to $z_x^{\mathsf T}B_0z_x=0$ for each used vector.
\end{lemma}

\begin{proof}
The displayed representation factors $R$ through a space of dimension $k$. In the other direction use the bilinear space with basis indexed by $V$ and pairing matrix $R$. Its radical consists of the vectors pairing to zero with every vector. By symmetry the left and right radicals agree. Quotient by this radical. The induced form is well defined and its dimension is $\rk R$. Take the images of the coordinate vectors in any basis of this quotient and pad by zeros up to $k$. Pad the matrix of the quotient pairing likewise. This gives the formula, including the assertion about diagonal values.
\end{proof}

Use one template on $\Gamma=\Ftwo^k$ for each of the $2^{k(k+1)/2}$ possible $B_0$, with table $B(u,v)=u^{\mathsf T}B_0v$. The finite description depends only on $k$. The label constraint for a zero diagonal is unary. At $k=0$ the vector space consists only of its zero vector and the only correction is zero. This proves the remaining cases of Theorem~\ref{thm:exact}.

If the allowed operations are specifically at most $k$ complementations within subsets, take just the dot product on $\Ftwo^k$ with unrestricted diagonal. For a sequence of subsets, the $i$-th bit of $z_x$ indicates membership in the $i$-th subset. Conversely an assignment of these bits specifies a sequence of subsets realizing the table on all distinct pairs. This identifies that problem exactly without imposing a congruence classification of symmetric forms in characteristic two. Similar restrictions to prescribed unions of disjoint types or to an explicitly given family of binary tables keep the same recognition proof.

\section{How much of a presentation is forced?}\label{sec:ambiguity}

An exact recognizer returns one presentation. Some features of this presentation may have been chosen arbitrarily. It is natural to ask whether an entry of the correction is forced, whether a second different correction exists, and how far apart two explanations can be. The bounded tuple in the recognition algorithm can include extra vertices specified by a query, even if they would not have been needed for recovery. This gives effective answers to these questions without computing automorphisms of the input.

Throughout this section let $\mathcal R(A)$ be the set of matrices arising from legal presentations for one of the parameter specifications in Theorem~\ref{thm:exact}. In the template case use the given family and its vertex lists. Different assignments yielding the same matrix represent one element of $\mathcal R(A)$. If the set is empty first report infeasibility.

\subsection{Local queries on several presentations}

\begin{proposition}\label{prop:jointquery}
Fix positive integers $m$ and $r$. One can decide whether there are $m$ legal presentations on the same input and a tuple of at most $r$ vertices satisfying a given Boolean test on the following data.
\begin{enumerate}[label=(\roman*)]
\item equalities of tuple entries and the original adjacencies among them,
\item the chosen tables and the assignments of labels at tuple entries in each presentation,
\item all entries of the $m$ corrections on pairs from the tuple, including diagonal entries.
\end{enumerate}
Specified positions of the tuple may be pinned to input vertices. One can also require the joint labels of the $m$ assignments at every other vertex to belong to a prescribed finite relation determined by its unary input color and the tables. Witnesses are obtainable. The running time has an absolute polynomial exponent and computable dependence on the previous parameters, $m,r$, the palette and the finite tests.
\end{proposition}

\begin{proof}
Use the same preliminary host $H$ and correction $P$ as in Section~\ref{sec:recognition}. For each genuine presentation $R_i$ there exists $X_i$ of size at most $D$ with $P=R_i$ on the complement square. Enlarge their union to include the query tuple. The enlarged set has at most $mD+r$ vertices, and all $m$ corrections agree with $P$ on the square of its complement. Thus one ordered exceptional set $X$ suffices for all the choices.

Enumerate the size of this set and the map of query positions into the ordered set, allowing repeated positions. Use existential variables for the distinct vertices of $X$ and predicates for any required pins. Guess the tables and labels on $X$ for all assignments. This determines the equalities and the correction entries of the query. The original edges of the query are first-order from \eqref{eq:readA}. The finite test can therefore be imposed immediately. Require the joint-label relation on any extra exceptional vertices that are outside the query.

For each presentation choose the sets $U_c$ separately and apply \eqref{eq:pairing}. On the common remaining graph, give each vertex a list of simultaneous assignments of the $m$ labels, keeping precisely those satisfying all the unary restrictions and the joint relation. A choice yields $m$ neighborhoods in the respective graphs induced on $X$. Each of those graphs is determined by the corresponding labels on $X$ and the input adjacencies there. Use the simultaneous list extension result of Section~\ref{sec:apices}. Its predicates are first-order from the chosen tuple and the vertex colors on $H$. The logical membership test and the witness procedure apply with the enlarged finite parameters.

Any successful choices lift to legal presentations, since within the remaining graph all products have already been forced. Conversely a tuple of genuine presentations supplies such choices by taking the union of the deletion sets and the query vertices, then reading the actual labels. This verifies both directions and the time bound.
\end{proof}

A simple application gives the set of possible bits at each position. Use $m=1$ and two pinned vertices and try both values. The whole table of possibilities requires at most $2n^2$ calls. It is equivariant under isomorphisms preserving the class specification. A correction is unique as a matrix if and only if this table has no position with two possible bits. A unique off-diagonal correction is equivalent to a unique simple base on the given vertex set, even when some diagonal choices remain undetermined. The output of the test need not be a presentation when one arbitrarily fills in the ambiguous bits. Correlations among the choices are essential.

\subsection{Measuring the diameter exactly}

We use a finite certificate for the inequality $\del(M,N)>s$. On the common vertex set form the graph with edges at disagreements and loops at diagonal disagreements. A cover may use either endpoint of a nonloop and must use the vertex of a loop. The minimum size of such a cover is exactly $\del(M,N)$.

\begin{lemma}[Small witness for a large cover number]\label{lem:cover}
If a finite graph, possibly with loops, has no cover of size at most $s\ge0$, it has an induced subgraph on at most $2(2^{s+1}-1)$ vertices with the same failure.
\end{lemma}

\begin{proof}
When $s=0$, keep any edge, using one or two vertices. Otherwise choose an edge with endpoint set $E$ of size one or two. For each $x\in E$, the graph obtained by deleting $x$ has no cover of size $s-1$ or less, since adjoining $x$ would cover the original graph. For each such deletion take an inductive witness. Keep the union of these witnesses with $E$. A cover on the union must contain some $x\in E$, leaving an insufficient budget on the witness for that deletion. The bound satisfies the recurrence $b_s=2+2b_{s-1}$ with $b_0=2$.
\end{proof}

\begin{theorem}[Exact ambiguity]\label{thm:diameter}
For the nonempty set $\mathcal R(A)$ one can compute
\[
 \max_{R_1,R_2\in\mathcal R(A)}\del(R_1,R_2)
\]
and find a pair attaining the maximum, with computable parameter dependence and an absolute polynomial exponent. The assertion holds also when disagreements on the diagonal are ignored.
\end{theorem}

\begin{proof}
Every presentation is at distance at most $D$ from $P$, hence the maximum is at most $2D$. For rank at most $k$ the bound can be reduced to $\min(2D,4(8b+1)k)$ by Corollary~\ref{cor:ambiguity}. For each threshold $s$ up to this bound ask whether a pair exists at distance greater than $s$. By Lemma~\ref{lem:cover} the question is equivalent to existence of a pair and a tuple of distinct vertices of length at most $2(2^{s+1}-1)$ such that their disagreement graph on this tuple has no cover of size at most $s$. For each possible tuple length this is a finite Boolean condition on the two matrices on the tuple, by testing all subsets of its positions of size at most $s$. Use Proposition~\ref{prop:jointquery}. Omitting loops in the finite tests gives the version ignoring the diagonal.

The answers determine the maximum. If it is positive, recover a pair for the threshold one below it. If it is zero, the same arbitrary feasible presentation can be used twice. All bounds on the tuple lengths depend on the parameters alone.
\end{proof}

This argument uses only the existence of a small witness and a procedure for testing all its patterns on a bounded tuple. It does not require enumerating all pairs in $\mathcal R(A)$ or treating the membership of a pair of corrections as an arbitrary binary relation on the host. In particular the disagreement graph can be dense near its exceptional vertices.

\subsection{Possible ranks and minimum descriptions}

The same local queries permit a direct test that a particular template assignment has rank at least $j$ as a condition on the sought assignment. A matrix has rank at least $j$ if and only if it has a nonsingular $j$ by $j$ submatrix. This uses at most $2j$ vertex names even if rows and columns overlap. Nonsingularity is a Boolean test on their induced correction entries. To impose an upper bound at the same time, one may restrict the family of labels permitted globally in each template. For any used label set $U\subseteq\Gamma_B$ the matrix of the assignment is obtained by repeating rows and columns of $B[U,U]$, with each label represented at least once. Its rank is $\rk B[U,U]$ by taking one representative per label and by the repetition factorization. Enumerate $U$ with the desired rank, disallow labels outside $U$, and require a representative of each in the tuple. The empty vertex set is treated separately. This computes the entire spectrum of possible ranks under a finite template specification.

For unrestricted binary rank subject to the minor constraint, test successive bounds $0,1,\ldots$ until one succeeds. If a presentation exists at optimum rank $k_*$ the total of these running times is bounded by a computable function of $k_*,\mathcal F$ times the same absolute polynomial power. If the class excludes even the one-vertex graph, a nonempty graph can have no base in the class. In general one must allow for the case in which every graph on the given number of vertices is inadmissible. A test of the empty graph on the input vertex set settles this issue by closure under edge deletion. When that graph is allowed, the choice $R=A$ and empty base gives rank at most $n$. An analogous procedure finds the least number of row types. These are parameterized optimization statements and impose no claim of polynomial time as the optimum grows.

\section{Canonical forms, witnesses and orbit estimates}\label{sec:maps}

We now return to isomorphism. We use the excluded-minor canonization theorem of Lokshtanov, Marcin Pilipczuk, Micha\l{} Pilipczuk and Saurabh \cite{LPPS}. We need its uniform version with an absolute polynomial exponent. The caveat about computability in that work affects this part of the paper, independently of the effective decision procedure in Section~\ref{sec:recognition}.

\subsection{Using an uncolored canonizer with a palette}

Suppose a graph $G$ excluding $K_s$ as a minor for $s\ge3$ has an ordered palette of vertex colors. We may assume that only the occurring colors are numbered, retaining their ordered dictionary. To a vertex of color number $i$ attach $i+2$ private leaves. The original vertices are precisely those of degree at least two, and the number of leaf neighbors recovers each color. Adding leaves cannot create a new $K_s$ minor. In any model a branch consisting of one leaf could have at most one adjacent branch, and a leaf in a larger branch can be removed while retaining every required adjacency and connectivity. Thus a model can be trimmed to the original graph. The number of added leaves is at most quadratic in the number of vertices when colors have been compressed.

The resulting uncolored graph can be canonized using \cite{LPPS}. Read off the original vertices in their canonical order, restore the color dictionary and discard the private leaves. A color-preserving isomorphism always extends, and any isomorphism of the expanded graphs restricts to one preserving colors. There can be many extensions of the same map due to permutations of leaves. We use this construction for comparing and canonizing the colored graphs, and do the counting on the original vertices.

\begin{proof}[Proof of Theorem~\ref{thm:canon}]
Take $h$ as in Section~\ref{sec:recognition} and choose $d=2^h$ by Lemma~\ref{lem:density}. Use Theorem~\ref{thm:main} with the supplied type bound $p$, or with $p=2^k$ for a rank bound. The construction itself needs only $d$. By Proposition~\ref{prop:structural}, on the promised class the graph $T_d(A)$ excludes
\[
 K_{h+2200(2d+1)p+9p}
\]
as a minor. It can therefore be canonized with the indicated parameter dependence. Use the palette method above for the distinguished sort and the record colors. Decode as in Lemma~\ref{lem:invert} to obtain a canonical copy of $A$. Pre-existing vertex colors can be included unchanged. If input membership is in question use Theorem~\ref{thm:exact} first.

Two canonical forms coincide precisely when the colored inputs are isomorphic. To obtain a map and count all maps with polynomially many comparisons, fix a source vertex order arbitrarily. Having matched a prefix of the order to distinct target vertices, give the pairs of the prefix corresponding private colors in addition to all previous colors. For the next source vertex, try every unused target vertex with a fresh common color. Equal canonical forms certify exactly the choices extendable to a full map. If the set is empty the current partial map cannot extend. Otherwise choose any such image and proceed. Inductively the current choices always admit an extension once the initial comparison succeeds.

At a stage with $m_i$ admissible images, the sets of extensions giving each image have the same cardinality. Composing two extensions, one inverted, gives a target automorphism fixing the prefix and taking one admissible image to another. Composition with it gives the bijection of the fibers. Thus the product of the $m_i$ over the stages is the exact answer, with the empty product equal to one. If the initial comparison fails the answer is zero. There are at most $n!$ maps and hence polynomially many output bits.

For generators run this procedure on a graph compared with itself, this time fixing the prefix pointwise. For each possible image of the next vertex, find an entire automorphism witnessing that choice by further pinning. These maps represent all cosets of the subgroup fixing the next vertex inside the current pointwise stabilizer. Collecting the representatives for all prefix lengths generates the whole group by descending through this chain. A single isomorphism from one graph to another, together with the automorphism generators of the source, describes every map. The construction uses polynomially many calls with absolute exponent, including any colors needed for the pins.
\end{proof}

For a colored instance with template lists one can distinguish the natural question of isomorphism preserving the supplied lists from isomorphism of the underlying graph alone. For the former, use the complete list information as extra input colors. For the latter ignore it in canonization, using the existence of a presentation only to bound the excluded minor of the output. There is no requirement for an isomorphism to respect a particular assignment found by the recognizer.

\subsection{A smaller error from one orbit}

The pointwise majority in \eqref{eq:orbit} can be computed without listing all orbit members. This gives a way to trade the running time of canonization for a better dependence of the approximation error on rank.

\begin{theorem}[Equivariant approximation with linear rank dependence]\label{thm:orbit}
For inputs in the rank-$k$ class of Theorem~\ref{thm:exact}, one can compute an equivariant binary matrix $P^\circ$ with
\[
 \del(P^\circ,R)\le16(8b+1)k
\]
simultaneously for every valid presentation, where $b=2^{h+1}+1$. The time is bounded as in Theorem~\ref{thm:canon}. In particular the bound on the error does not involve $2^k$. One can additionally enforce rank at most $k$ with error $O(bk(k+1))$.
\end{theorem}

\begin{proof}
Form the canonical copy $A_{\rm can}$ and find an isomorphism to it. Apply the deterministic recognition and witness algorithm on this fixed numbered copy to get one valid $R_0$. All choices in this step are made in its numbering. Compute generators of $\aut(A_{\rm can})$, respecting any immutable colors relevant to admissibility. Use the uniform distribution on this finite group to transport $R_0$. All resulting matrices are admissible. At a position $(x,y)$ the probability of a one equals the fraction of ordered pairs in the orbit of $(x,y)$ carrying a one in $R_0$. Indeed the maps sending a given pair to a fixed orbit member form a coset of its stabilizer and so the fiber sizes are equal.

Compute these pair orbits by closing the set of at most $n^2$ pairs under the generators and their inverses. Take the majority in each orbit, resolving ties with zero. The result on $A_{\rm can}$ is invariant under its entire automorphism group. Its pullback is consequently independent of the chosen isomorphism to the canonical copy. Isomorphic inputs have the same numbered copy and the same deterministic assignment on that copy, which proves equivariance. The estimate follows from \eqref{eq:orbit}. Apply Theorem~\ref{thm:rankpres} with its error bound to obtain the rank-restricted variant. At $k=0$ use the zero matrix directly.
\end{proof}

The transformations involved have different guarantees. In Theorem~\ref{thm:main} the polynomial exponent and constants are independent of rank, and the answer estimates the correction up to an exceptional set polynomial in the number of types. Theorem~\ref{thm:orbit} invokes a more expensive canonical form and produces an error linear in rank, which can be much smaller than the number of types. The number of distinct rows of the orbit estimate is at most $2^{k+32(8b+1)k}$ by its rank bound from the deletion distance. The procedure does not assume that the full set of feasible assignments forms one orbit.

\subsection{Why one cannot demand an invariant exact witness}

Even with a canonical form one cannot in general return an equivariant exact assignment on the input vertices. Consider a graph on two vertices with one edge. Require an empty base, realized for instance by forbidding a single edge as a minor, and a table with two labels, zero diagonal and ones between them. Every exact assignment must give the two vertices different labels. The input has an automorphism swapping them. If the label names are fixed there is no invariant assignment.

For a failure at the level of the correcting matrix itself, take the complete graph on four vertices, require a forest base by forbidding $K_3$ as a minor, and impose a zero-diagonal correction of rank at most two. A cut separating the vertices into two pairs has adjacency of binary rank two. Removing its four cross edges leaves two independent edges, a forest. The only symmetric zero-diagonal matrices invariant under every permutation are the zero matrix and the adjacency matrix of the complete graph. The zero correction leaves a cycle. The complete adjacency is $I+\mathbf 1\mathbf 1^{\mathsf T}$ over $\Ftwo$ and is invertible in even order, as its square is $I$. Its rank exceeds two. Thus a valid correction exists with no invariant valid correction. This explains why recognition produces a witness with choices and the equivariant conclusions use approximation or an encoded canonical copy.

\section{Common agreement and limits of the estimates}

We end by separating two quantifier orders concerning exceptional vertices. The recovery theorem provides one matrix that works against all presentations, with a potentially different set of vertices removed for each. The diameter theorem bounds how many must be removed to make any specified pair agree. There need not be a small set whose removal settles all possible pairs at once. This remains the case for forests and a constant rank.

\subsection{A common deletion problem}

For an input with legal presentations define
\[
 \Delta_{\rm all}(A)=\min\{|X|:
       R[V\setminus X,V\setminus X]\text{ is the same for all }
              R\in\mathcal R(A)\}.
\]
This quantity depends on the presentation specification, which is held fixed in the notation. Let $U$ be the graph, with loops allowed, having precisely the positions where both correcting bits are possible. It is available from the pinned queries of Section~\ref{sec:ambiguity}.

\begin{proposition}\label{prop:common}
The common deletion number is the minimum cover number of $U$. For an additional budget $s$ one can decide whether $\Delta_{\rm all}(A)\le s$ and return such a set with computable parameter dependence in $s$ and the parameters of Theorem~\ref{thm:exact}, and an absolute polynomial exponent. A positive answer gives a common corrected submatrix, and a negative answer admits a certificate consisting of a bounded family of legal presentations with no common deletion of that size.
\end{proposition}

\begin{proof}
The first assertion follows entry by entry. A vertex set leaves only forced entries exactly when it meets every uncertain pair. To decide with budget $s$, use a branch for each endpoint of one uncovered edge, taking that endpoint into the cover. A loop gives just one branch. Reduce the budget by one and remove all covered edges. Terminate successfully if there are no remaining edges, and unsuccessfully if the budget runs out with an uncovered edge. The tree has at most $2^{s+1}-1$ nodes for nonnegative budgets. Every cover must follow at least one branch. On success read off the forced entries outside the cover.

On failure Lemma~\ref{lem:cover} supplies an induced witness with at most $2(2^{s+1}-1)$ vertices, obtainable from the edges chosen in the failed recursion. For every uncertain position there retain one presentation giving zero and one giving one, obtained by the pinned queries. It suffices to retain these pairs for the positions used in the recursive witness. A deletion set of size at most $s$ misses at least one of the witness edges, so the corresponding two presentations still disagree. The number of presentations required for this certificate is bounded by a function of $s$ alone.
\end{proof}

\begin{example}[Small pairwise ambiguity and no small common cover]
Let the observation be the empty graph on $n\ge3$ vertices. Impose a zero diagonal, rank at most two and a forest base. In addition to the zero presentation, for each vertex $v$ use the adjacency of the full star centered at $v$ as both summands. This adjacency has rank two since its rows have two distinct nonzero values with disjoint supports. Every off-diagonal position is uncertain, and the diagonal is fixed. Hence $\Delta_{\rm all}(A)=n-1$. Yet every pair of legal presentations, even allowing forests other than these stars, has bounded deletion distance by Corollary~\ref{cor:ambiguity} with $b=3$ and $k_1,k_2\le2$. The bound is independent of $n$.
\end{example}

The example also explains why it can be wasteful to delete every vertex that participates in a disagreement between two candidate reconstructions. Even one star contributes the entire vertex set to this rule. The scale test in Section~\ref{sec:unknown} compares the size of covers of disagreement positions instead.

\subsection{Questions left by the proof}

The algorithmic estimates can be summarized in terms of the input information. For an elementary polynomial-time recovery with an available density bound we get $O((d+1)p)$ error. The rank specialization uses $p=2^k$. With exact recognition and canonization on an excluded-minor base, Theorem~\ref{thm:orbit} gives a linear rank dependence in the error. A natural remaining problem is whether the linear rank bound on error can be achieved in polynomial time with absolute constants on all inputs satisfying \eqref{eq:hereditary}, using $d$ and $k$ as bounds. The rank of a difference of two genuine presentations in Lemma~\ref{lem:sparserank} is small. That argument does not ensure a comparably small rank for differences between an arbitrarily chosen estimate and the hidden answer.

A second issue is obtaining both a rank constraint on the output and the smaller rank-dependent error at once. The penalty in \eqref{eq:rankcut} ensures the rank constraint by charging any excess rank more than a feasible deletion. It can pay that penalty once for every direction of rank lost. A stronger claim would need to control that loss, or to keep enough independent rows during the recovery itself.

Finally the computable preprocessing in Theorem~\ref{thm:eliminate} does not provide a manageable numerical bound for the obstructions. Its stopping criterion asks for simultaneous positive minor models on a bounded-treewidth witness, with parameters depending on the previous tests. Explicit bounds for special attachment graphs or small forbidden families could be much smaller. Improving them would affect recognition and the query algorithms. To obtain a computable factor for the canonization argument as presented, one also needs a corresponding canonization theorem for the sparse host.

\section*{Disclosure}
This manuscript was developed with substantial AI assistance in mathematical research, literature search, drafting and proof review. No formal verification or numerical experiment is claimed.

\end{document}